\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\setlist{leftmargin=2.2em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Li}{\operatorname{Li}_2}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\fg}{\mathfrak{g}}
\newcommand{\fa}{\mathfrak{a}}

\newcommand{\cW}{\mathcal{W}}

\title[A two-variable family containing the fifth-order mock theta functions, IV]{A two-variable family containing the fifth-order mock theta functions, IV: roots of unity of odd order}
\author{Mario Klingemann}
\address{Munich, Germany}
\date{30 December 2026}

\begin{document}

\begin{abstract}
For the family $F(z;q)=\sum_{n\ge0}z^nq^{n(n+1)/2}(-q;q)_n$ of the first three parts, with $z$ on the unit circle, we determine the behaviour as $q$ tends radially to a root of unity $\zeta$ of odd order $m$. Let $z^m=e^{2\pi i\alpha}$, $|\alpha|\le\frac12$. For $|\alpha|<a_0=0.10737$ the function grows like $t^{-1/2}e^{R(\alpha)/(m^2t)}$ times an explicit finite amplitude, where $q=\zeta e^{-t}$ and $R(\alpha)$ is the real part of the saddle value of a dilogarithm potential whose imaginary part is the tetrahedron volume of Part~I. For $|\alpha|>a_0$ it is bounded and tends to the first $m$ terms of the series at $\zeta$ divided by $1-2z^m$. At even order there is no growth. The amplitude is the first entry of an eigenvector of the matrix that carries the recurrence of the Rogers--Ramanujan continued fraction once around at $\zeta$; at $z=1$ Schur's evaluation gives its size and its zeros, and so the size of the mock theta function $\psi_1$ at every root of unity of odd order. At $\zeta=e^{2\pi i/X}$ the exact formula of Part~I gives the odd counterparts of its finite formula and of the volume rule, and expresses the radial limit by state integrals of Faddeev's quantum dilogarithm.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
This is the fourth part of a series (\cite{I}, \cite{II}, \cite{III}) on the family
\[
F(z;q)=\sum_{n\ge0}z^n\,q^{n(n+1)/2}\,(-q;q)_n ,
\]
which contains Ramanujan's fifth-order mock theta functions $\psi_1(q)=F(1;q)$ and $\psi_0(q)=q\,F(q;q)$. In \cite{I} the variable $q$ was a root of unity $e^{2\pi i/X}$ of even order, where the series terminates, and the order went to infinity: for $z$ on the unit circle the finite sum grows at the rate $\Vol(z)/2\pi$, the volume of an ideal tetrahedron. There it was said that the odd orders are a different matter: the series does not terminate, the dual nome tends to $-1$, and $F$ has no radial limit in general.

Here the root of unity $\zeta=e^{2\pi ih/m}$ is fixed and $q=\zeta e^{-t}$ tends to it along the radius, $t\to0^+$, with $z=e^{2\pi ia}$ on the unit circle. Only $z^m=e^{2\pi i\alpha}$, $-\frac12<\alpha\le\frac12$, matters for the size.

\subsection{The results}
Let $w$ be the root of $w^2+w=z^{-m}$ in the unit disc, and $V_\alpha(X^*)$ the value at its saddle $X^*=-\log w$ of the potential $2\pi i\alpha X-X^2/2+\Li(-e^{-X})+\pi^2/12$; its real part $R(\alpha)$ decreases from $\pi^2/60$ at $\alpha=0$ to $-\pi^2/3$ at $\alpha=\frac12$ and has one zero, $a_0=0.10737$.

\emph{Growth along the radius} (Theorems \ref{thm:odd}, \ref{thm:even}). At odd order $m$,
\[
F(z;\zeta e^{-t})=\Bigl(\frac{2\pi\,(1+w)}{m^2t\,(1+2w)}\Bigr)^{1/2}e^{V_\alpha(X^*)/(m^2t)}\,\bigl(\fg\,A+O(t)\bigr)+O(1),
\]
with a finite sum $A$ of $m$ terms, the amplitude, and an explicit factor $\fg\ne0$. So $F$ grows like $t^{-1/2}e^{R(\alpha)/(m^2t)}$ when $z^m$ is within $a_0$ of a turn from $1$ and $A\ne0$, and it is bounded when $z^m$ is farther away. At even order it is bounded for every $z$ and tends to the value of the series at $\zeta$, where it terminates (for $h=1$ this is the finite sum of \cite{I}). The imaginary part of the same saddle value is $\pm\Vol(z^m)$: one number carries the rate of \cite{I} in its imaginary part and the rate of the radial growth in its real part.

\emph{The bounded term} (Theorem \ref{thm:bounded}). The term $O(1)$ is $F_{[m]}(z;\zeta)/(1-2z^m)+O(t)$, where $F_{[m]}$ is the sum of the first $m$ terms of the series at $q=\zeta$. So where $F$ is bounded it has a radial limit, which is a finite sum divided by one minus the ratio $2z^m$ of consecutive blocks of the divergent series; the same number is minus the value at $\zeta$ of the other half of the bilateral series, and the bilateral series tends to $0$.

\emph{The amplitude} (Theorem \ref{thm:amp}, Corollary \ref{cor:z1}). $A$ is the first entry of an eigenvector, for the eigenvalue $1+w$, of the $2\times2$ matrix that carries the recurrence of the Rogers--Ramanujan continued fraction with the parameter $1/z$ once around at $q=\zeta$. It vanishes if and only if two polynomial conditions hold, for at most $(m-1)/2$ values of $z$. At $z=1$ Schur's evaluation of his polynomials at roots of unity gives $|\fg A|=(m/2)^{1/2}\cdot(1,\ \varphi^{-1},\ (\sqrt5/\varphi)^{1/2},\ 0)$ according to $m\equiv\pm1$, $m\equiv\pm2$, $5\mid m$ with $h\equiv\pm1$, $5\mid m$ with $h\equiv\pm2$ modulo $5$ ($\varphi$ the golden ratio), and with it the size of $\psi_1$ along the radius at every root of unity of odd order, without the transformation law of $\psi_1$.

\emph{Through the exact formula} (Theorems \ref{thm:finite}, \ref{thm:volume}, Corollary \ref{cor:radial}). At $\zeta=e^{2\pi i/X}$, $X$ odd, the exact formula of \cite{I} gives $F_{[X]}(z;\zeta)$ as the same combination of a kernel integral and two state integrals of Faddeev's quantum dilogarithm as at even $X$, with the kernel integral multiplied by $1-2z^X$. So the first $X$ terms grow with $X$ at the rate $\Vol(z)/2\pi$, as the whole series does at even $X$, and the radial limit of $F$, where it exists, is expressed by state integrals.

\subsection{What is new, and what is not}
The radial behaviour of mock theta functions at roots of unity has been studied since Ramanujan's last letter; at $z=1$ the statement on the bounded term is in print \cite{BKLMR}, and identities between a series that converges at a root of unity and the first terms of one that diverges there are called antiquantum in \cite{FM}, where values with a continuous variable occur. For genuine Nahm sums, with positive terms, the asymptotics at roots of unity with a constant given by a cyclic quantum dilogarithm are a theorem of Garoufalidis and Zagier \cite{GZ}; our factor $\fg$ corresponds to their constant and $A$ to their finite sum, but their theorem and its proof do not cover $F$, where the terms are complex, the saddle is complex, and there is a regime without growth. The $2\times2$ matrix, its trace, determinant and eigenvalues are known from the theory of the Rogers--Ramanujan continued fraction at roots of unity \cite{Sch,Hu,CN,BM}. A search of the literature (Section \ref{sec:comp}) did not find: the growth with a continuous variable $z$ on the circle; the threshold $a_0$; the limit $F_{[m]}/(1-2z^m)$ for $z\ne1$; the amplitude as an eigenvector of that matrix; or Theorems \ref{thm:finite} and \ref{thm:volume}. This is a statement about a search, not a claim of priority.

\subsection{What is assumed}
Sections \ref{sec:setting}--\ref{sec:amplitude} use no result of the earlier parts. Section \ref{sec:state} uses \cite{I}: the exact formula, the continuity of the integrals at real $x$, the asymptotics of the two state integrals and the bound for the kernel integral. All statements labelled theorem, proposition, lemma or corollary are proved here given these inputs and two classical facts that are quoted (Schur's polynomial identities in Lemma \ref{lem:schur}, and Euler's partial fractions in the proof of Theorem \ref{thm:bounded}); they are formalised in Lean, with the exceptions named in Section \ref{sec:comp}. No step is computer-assisted. Remarks \ref{rem:amp} and \ref{rem:stokes} report results of the project repository that are not proved in this paper; they are marked as such.

\subsection{What is not in this part}
The zeros of the amplitude for $z\ne1$ (Remark \ref{rem:amp} (b)); the growth of $F$ at a zero of the amplitude (Remark \ref{rem:amp} (c)); the function $\psi_0$, where $z=q$ moves with $q$; the behaviour of the dual series of \cite{I} as the dual nome tends to $-1$, which shows the threshold $a_0$ as a Stokes phenomenon and identifies the amplitude with a combination of state integrals (Remark \ref{rem:stokes}); bounds that are uniform in $z$; and the roots $e^{2\pi ih/k}$ with $h\ne1$ through the exact formula. These are in the repository and are planned for later parts.

\subsection{Plan}
Section \ref{sec:setting}: notation, the saddle, the two theorems on growth. Sections \ref{sec:block}--\ref{sec:saddle}: the terms of the series on a block as an analytic function, a summation formula, Laplace's method, and the saddle. Sections \ref{sec:proofodd}, \ref{sec:proofeven}: the proofs of the two theorems. Section \ref{sec:bounded}: the bounded term. Section \ref{sec:amplitude}: the amplitude. Section \ref{sec:state}: the root $e^{2\pi i/X}$ through the exact formula. Section \ref{sec:comp}: formalisation, computations, the literature search, and the concordance with the project repository.

\section{Setting, and the growth along a radius}\label{sec:setting}

\subsection{Notation}
As in \cite{I},
\[
F(z;q)=\sum_{n\ge0}z^n\,q^{n(n+1)/2}\,(-q;q)_n\qquad(|q|<1),
\]
with $(u;q)_n=\prod_{k=0}^{n-1}(1-uq^k)$. Throughout, $m\ge1$ and $h$ are coprime integers, $\zeta=e^{2\pi ih/m}$, and
\[
q=\zeta\,e^{-t}\quad(t>0),\qquad T=m^2t,\qquad Q=e^{-mt}.
\]
The variable $z$ is on the unit circle: $z=e^{2\pi ia}$ with $a$ real, and $\alpha$ is the number with
\[
z^m=e^{2\pi i\alpha},\qquad-\tfrac12<\alpha\le\tfrac12 .
\]
All logarithms and powers are principal. The letters $C$, $c$ stand for positive constants that may depend on $m$, $h$ and $a$ but not on $t$; an $O(\cdot)$ is meant in the same way.

\subsection{The potential and its saddle}
On the half-strip $\{X=s+iy:\ s\ge0,\ |y|<\pi\}$ let
\begin{equation}\label{eq:V}
U(X)=-\frac{X^2}2+\Li(-e^{-X})+\frac{\pi^2}{12},\qquad V_\alpha(X)=2\pi i\alpha\,X+U(X),\qquad\Phi=\re V_\alpha .
\end{equation}
Here $-e^{-X}$ lies in the closed unit disc and is not $1$, so $\Li$ is the principal branch. For $|\alpha|<\frac12$ the equation
\begin{equation}\label{eq:shape}
w^2+w=e^{-2\pi i\alpha}
\end{equation}
has exactly one root $w$ in the open unit disc (Lemma \ref{lem:saddle}). Let
\begin{equation}\label{eq:saddle}
X^*=-\log w,\qquad y=e^{-X^*/m}=w^{1/m},\qquad\beta=\frac{1+2w}{1+w},\qquad R(\alpha)=\re V_\alpha(X^*).
\end{equation}
The point $X^*$ is the saddle of $V_\alpha$, and $V_\alpha''(X^*)=-\beta$. By Lemma \ref{lem:saddle} the function $R$ is even, continuous on $[-\frac12,\frac12]$ after the value $-\pi^2/3$ is given to it at $\pm\frac12$, strictly decreasing on $[0,\frac12]$, with $R(0)=\pi^2/60$; so it has exactly one zero in $(0,\frac12)$,
\[
a_0=0.1073658418\ldots
\]
The equation \eqref{eq:shape} is the equation $W^2+W=1/z$ of \cite[(2.8)]{I} for the point $z^m$ of the circle.

\subsection{Odd order}
For odd $m$ and $|\alpha|<\frac12$ put
\begin{equation}\label{eq:A}
A=A(h/m;z)=\sum_{r=0}^{m-1}\zeta^{r(r+1)/2}\prod_{k=1}^{r}z\,y\,(1+\zeta^ky),\qquad\fg=y^{1/2}\prod_{\rho=1}^{m}\Bigl(\frac{1+\zeta^\rho y}{1+\zeta^\rho}\Bigr)^{\rho/m-1/2},
\end{equation}
with $y^{1/2}=e^{-X^*/(2m)}$. We call $A$ the \emph{amplitude}. The factor $\fg$ is not $0$.

\begin{theorem}[odd order]\label{thm:odd}
Let $m$ be odd.

\textup{(a)} Let $|\alpha|<\frac12$. As $t\to0^+$,
\[
F(z;\zeta e^{-t})=\Bigl(\frac{2\pi}{m^2t\,\beta}\Bigr)^{1/2}e^{V_\alpha(X^*)/(m^2t)}\,\bigl(\fg\,A+O(t)\bigr)+O(1),
\]
with the root of positive real part.

\textup{(b)} Hence: for $|\alpha|<a_0$ and $A\ne0$,
\[
\log\bigl|F(z;\zeta e^{-t})\bigr|=\frac{R(\alpha)}{m^2t}+\frac12\log\frac1t+\log\Bigl|\Bigl(\frac{2\pi}{m^2\beta}\Bigr)^{1/2}\fg\,A\Bigr|+O(t);
\]
for $|\alpha|=a_0$, $F(z;\zeta e^{-t})=O(t^{-1/2})$; and for $a_0<|\alpha|\le\frac12$, the value $\alpha=\frac12$ included, $F(z;\zeta e^{-t})=O(1)$.
\end{theorem}

\begin{theorem}[even order]\label{thm:even}
Let $m$ be even and $|z|=1$. There are $t_0>0$ and $C$, depending on $m$ only, such that for $0<t\le t_0$
\[
\Bigl|F(z;\zeta e^{-t})-\sum_{n=0}^{m/2-1}z^n\,\zeta^{n(n+1)/2}\,(-\zeta;\zeta)_n\Bigr|\le C\,t .
\]
\end{theorem}

So at a root of unity of odd order $m$ the function $F(z;\cdot)$ grows along the radius on $m$ arcs of the $z$-circle, of half-width $a_0/m$ around the $m$-th roots of unity, except at the zeros of the amplitude; outside the closures of these arcs it is bounded. At even order it does not grow for any $z$, and its radial limit is the value of the series at the root of unity itself, where it terminates. For $h=1$ this finite sum is the one of \cite[Theorem 2.4]{I}, whose size for large even $m$ is given by the volume rule \cite[Theorem 2.5]{I}.

\begin{remark}\label{rem:first}
(a) \emph{The saddle equation.} $(zy)^m(1+y^m)=e^{2\pi i\alpha}\,w\,(1+w)=1$. So the sequence $c_r=\prod_{k=1}^r zy\,\zeta^k(1+\zeta^ky)$, of which $A$ is a sum with $\zeta^{r(r+1)/2}=\prod_{k\le r}\zeta^k$, has the period $m$ in $r$ (Lemma \ref{lem:cyclic}).

(b) \emph{Order one.} For $m=1$: $\zeta=1$, $A=1$, $\fg=(w(1+w)/2)^{1/2}$, and the leading term of Theorem \ref{thm:odd} is
\[
(1+w)\,w^{1/2}\Bigl(\frac{\pi}{t\,(1+2w)}\Bigr)^{1/2}e^{V_\alpha(X^*)/t}.
\]
This is the term $\Pi$ of \cite[Section 2.5]{I}, there at $t=-2\pi i/X$ and here at real $t$: the radial behaviour of $F(z;q)$ as $q\to1^-$, for every $z\ne-1$ on the unit circle.

(c) \emph{One saddle value, two rules.} $\im V_\alpha(X^*)=D_{BW}(-w)$, with the Bloch--Wigner function $D_{BW}(\xi)=\im\Li(\xi)+\arg(1-\xi)\log|\xi|$, and $|D_{BW}(-w)|=\Vol(z^m)$, the volume of \cite[Section 2.4]{I}. Indeed $V_\alpha(X^*)=\Li(-w)-\frac12\log^2w-2\pi i\alpha\log w+\frac{\pi^2}{12}$, so $\im V_\alpha(X^*)=\im\Li(-w)-\log|w|\,(\arg w+2\pi\alpha)=\im\Li(-w)+\log|w|\,\arg(1+w)$, by $\arg w+\arg(1+w)=-2\pi\alpha$ (proof of Lemma \ref{lem:saddle} (a)). The other root of \eqref{eq:shape} is $-1-w$, and $D_{BW}(1+w)=-D_{BW}(-w)$. So
\[
V_\alpha(X^*)=R(\alpha)\pm i\,\Vol(z^m):
\]
the imaginary part is the rate of the growth with the order at the even roots of unity \cite[Theorem 2.5]{I}, the real part is the rate of the growth along the radius at a fixed root of odd order.

(d) \emph{What the theorem does not give.} The term $O(1)$ in (a) is not uniform as $\alpha\to0$ in the proof below; it is evaluated in Section \ref{sec:bounded}. If $A=0$, part (a) gives only $F=O(t^{1/2}e^{R(\alpha)/(m^2t)})+O(1)$; the zeros of $A$ are the subject of Section \ref{sec:amplitude}.
\end{remark}

\section{The terms on a block}\label{sec:block}

With $n=jm+r$, $0\le r<m$, the terms of the series are values at the integers $j$ of analytic functions. This needs the size of an infinite product near a root of unity.

\begin{lemma}\label{lem:product}
Let $\varrho(v)=1/(1-e^{-v})-1/v-\frac12$. There is an absolute constant $C_0$ such that for $0<\tau\le1$, $Q=e^{-2\tau}$ and all $u$ with $|u|\le1$, $u\ne1$,
\[
\log\frac1{(u;Q)_\infty}=\frac{\Li(u)}{2\tau}-\frac12\log(1-u)+E(u,\tau),\qquad|E(u,\tau)|\le\frac{C_0\,\tau}{|1-u|},
\]
where $E(u,\tau)=\sum_{k\ge1}u^k\varrho(2k\tau)/k$.
\end{lemma}

\begin{proof}
For $|u|<1$, $\log(1/(u;Q)_\infty)=\sum_{k\ge1}u^k/(k(1-Q^k))$, and $1/(1-e^{-2k\tau})=1/(2k\tau)+\frac12+\varrho(2k\tau)$; this gives the formula. The function $\varrho$ is smooth on $[0,\infty)$, $\varrho(v)=v/12+O(v^3)$ at $0$ and $\varrho(v)=\frac12-1/v+O(e^{-v})$ at infinity; so $\sigma(v)=\varrho(v)/v$ has $|\sigma'(v)|\le C\min(v,v^{-2})$, and $\int_0^\infty|\sigma'|<\infty$. The coefficients $e_k=\varrho(2k\tau)/k=2\tau\,\sigma(2k\tau)$ tend to $0$ and $\sum_k|e_k-e_{k+1}|\le4\tau^2\int_0^\infty|\sigma'(2\tau v)|\,dv=2\tau\int_0^\infty|\sigma'|$. With $|u+\dots+u^k|\le2/|1-u|$, summation by parts gives the convergence of the series $E$ for $|u|\le1$, $u\ne1$, locally uniformly, and the bound. Both sides of the formula are continuous on that set, since $(u;Q)_\infty$ vanishes only at $u=1$ and outside the unit disc.
\end{proof}

For odd $m$ and $0\le r<m$ let $\varepsilon_\rho=1$ for $\rho\le r$ and $\varepsilon_\rho=0$ for $\rho>r$, and for complex $x$ with $|\im x|<\pi/T$ let
\begin{equation}\label{eq:fr}
f_r(x)=\zeta^{r(r+1)/2}\,z^r\,e^{2\pi i\alpha x}\,e^{-t(mx+r)(mx+r+1)/2}\prod_{\rho=1}^{m}\frac{(u^0_\rho;Q)_\infty}{(u_\rho(x);Q)_\infty},
\end{equation}
with $u^0_\rho=-\zeta^\rho e^{-\rho t}$ and $u_\rho(x)=-\zeta^\rho\,e^{-(\rho+m\varepsilon_\rho)t}\,e^{-mtx}$.

\begin{lemma}\label{lem:block}
Let $m$ be odd.

\textup{(a)} $f_r$ is analytic in the strip $|\im x|<\pi/T$, and for every integer $j\ge0$ and $n=jm+r$,
\[
f_r(j)=z^n\,q^{n(n+1)/2}\,(-q;q)_n .
\]

\textup{(b)} Let $0<y_1<\pi$. There are $t_0>0$ and $C$ such that for $0<t\le t_0$, $\re x\ge0$ and $|\im x|\le y_1/T$, with $X=Tx$ and $Y=e^{-X/m}$,
\[
f_r(x)=e^{V_\alpha(X)/T}\,\bigl(\fa_r(X)+\epsilon_r(X,t)\bigr),\qquad|\epsilon_r|\le C\,t,
\]
\[
\fa_r(X)=\zeta^{r(r+1)/2}\,(zY)^r\prod_{\rho=1}^{r}(1+\zeta^\rho Y)\cdot\fg(Y),\qquad\fg(Y)=Y^{1/2}\prod_{\rho=1}^{m}\Bigl(\frac{1+\zeta^\rho Y}{1+\zeta^\rho}\Bigr)^{\rho/m-1/2},
\]
with $Y^{1/2}=e^{-X/(2m)}$; and $|\fa_r|\le C$ on that set.
\end{lemma}

At $X=X^*$ we have $Y=y$, $\fg(Y)=\fg$ and $\sum_r\fa_r(X^*)=\fg\,A$.

\begin{proof}
(a) A factor of $(u_\rho(x);Q)_\infty$ vanishes only if $\zeta^\rho e^{-mtx}$ is a negative real number, that is $mt\,\im x\equiv2\pi h\rho/m-\pi\pmod{2\pi}$, or $T\,\im x\equiv2\pi h\rho-m\pi\equiv\pi\pmod{2\pi}$, since $m$ is odd. This needs $|\im x|\ge\pi/T$. So $f_r$ is analytic in the strip. Let $j\ge0$ be an integer and $n=jm+r$. The integers $1\le k\le n$ with $k\equiv\rho\pmod m$, $1\le\rho\le m$, are $k=\rho+lm$ with $0\le l\le j-1+\varepsilon_\rho$, so
\[
(-q;q)_n=\prod_\rho\prod_{l=0}^{j-1+\varepsilon_\rho}\bigl(1+\zeta^\rho e^{-(\rho+lm)t}\bigr)=\prod_\rho(u^0_\rho;Q)_{j+\varepsilon_\rho}=\prod_\rho\frac{(u^0_\rho;Q)_\infty}{(u^0_\rho Q^{j+\varepsilon_\rho};Q)_\infty},
\]
and $u^0_\rho Q^{j+\varepsilon_\rho}=u_\rho(j)$. Next, $n(n+1)-r(r+1)=jm(jm+2r+1)$ is even and divisible by $m$, and $m$ is odd, so $n(n+1)/2\equiv r(r+1)/2\pmod m$ and $q^{n(n+1)/2}=\zeta^{r(r+1)/2}e^{-tn(n+1)/2}$. Last, $z^n=z^r\,e^{2\pi i\,ma\,j}=z^r\,e^{2\pi i\alpha j}$.

(b) \emph{The points $u$.} Let $u=-\zeta^\rho\lambda\,e^{-i\eta/m}$ with $0\le\lambda\le1$ and $|\eta|\le y_1$. Then $|u|\le1$, and the argument of $\zeta^\rho e^{-i\eta/m}$ differs from $\pi$ by $(2\pi h\rho-m\pi-\eta)/m$ modulo $2\pi$; here $2\pi h\rho-m\pi$ is an odd multiple of $\pi$, so this difference is at least $(\pi-y_1)/m$ in absolute value. Hence $|1-u|\ge\delta_0:=\sin((\pi-y_1)/m)$. The points $u_\rho(x)$ (with $\lambda=e^{-(\rho+m\varepsilon_\rho)t-mt\re x}$, $\eta=T\im x$), $u^0_\rho$ (with $\eta=0$) and $-\zeta^\rho Y$ are of this form.

\emph{The products.} By Lemma \ref{lem:product} with $2\tau=mt$, for such $u$: $\log(u;Q)_\infty=-\Li(u)/(mt)+\frac12\log(1-u)+O(t)$. For $v=-\zeta^\rho Y$ and $\theta=\rho+m\varepsilon_\rho\le2m$,
\[
\Li(ve^{-\theta t})-\Li(v)=\int_0^{\theta t}\log(1-ve^{-\sigma})\,d\sigma=\theta t\,\log(1-v)+O(t^2),
\]
because the derivative of $\log(1-ve^{-\sigma})$ in $\sigma$ is $ve^{-\sigma}/(1-ve^{-\sigma})$, at most $1/\delta_0$ in modulus; and $\log(1-ve^{-\theta t})=\log(1-v)+O(t)$. So, uniformly on the set of (b),
\[
\log(u_\rho(x);Q)_\infty=-\frac{\Li(-\zeta^\rho Y)}{mt}+\Bigl(\frac12-\frac\rho m-\varepsilon_\rho\Bigr)\log(1+\zeta^\rho Y)+O(t),
\]
and the same for $u^0_\rho$ with $Y=1$ and $\varepsilon_\rho=0$. For $|Y|\le1$,
\[
\sum_{\rho=1}^{m}\Li(-\zeta^\rho Y)=\sum_{k\ge1}\frac{Y^k}{k^2}\sum_\rho(-\zeta^\rho)^k=\frac{\Li(-Y^m)}{m},
\]
because $\sum_\rho(-\zeta^\rho)^k$ is $m\,(-1)^{k/m}$ if $m\mid k$ (as $m$ is odd) and $0$ otherwise. With $Y^m=e^{-X}$ and $\Li(-1)=-\pi^2/12$:
\begin{multline*}
\log\prod_\rho\frac{(u^0_\rho;Q)_\infty}{(u_\rho(x);Q)_\infty}=\frac{\Li(-e^{-X})+\pi^2/12}{T}\\
+\sum_\rho\Bigl(\frac\rho m-\frac12\Bigr)\log\frac{1+\zeta^\rho Y}{1+\zeta^\rho}+\sum_{\rho\le r}\log(1+\zeta^\rho Y)+O(t).
\end{multline*}

\emph{The other factors.} $mx=X/(mt)$, so $t(mx+r)(mx+r+1)/2=X^2/(2T)+X(2r+1)/(2m)+t\,r(r+1)/2$ and $e^{-t(mx+r)(mx+r+1)/2}=e^{-X^2/(2T)}\,Y^{r+1/2}\,(1+O(t))$; and $e^{2\pi i\alpha x}=e^{2\pi i\alpha X/T}$. Multiplying, $f_r=e^{V_\alpha(X)/T}\,\fa_r(X)\,e^{O(t)}$. On the set of (b) the factors of $\fa_r$ are bounded ($|Y|\le1$, $\delta_0\le|1+\zeta^\rho Y|\le2$), so $|\fa_r|\le C$ and $\epsilon_r=\fa_r\,(e^{O(t)}-1)=O(t)$.
\end{proof}

\section{Two classical tools}\label{sec:tools}

For real $c$ let $\Gamma(c)$ be the path from $\frac12$ along the vertical segment to $\frac12+ic$ and then along the horizontal half-line to $+\infty+ic$.

\begin{lemma}[a summation formula]\label{lem:sum}
Let $\eta>0$, and let $f$ be analytic in a neighbourhood of $\{\re x\ge\frac12,\ |\im x|\le\eta\}$ with $|f(x)|\le C/(1+|x|^2)$ there. Let $0<\eta_+,\eta_-\le\eta$ and $-\eta\le\eta_0\le\eta$. Then
\[
\sum_{j\ge1}f(j)=\int_{\Gamma(\eta_0)}f(x)\,dx+\int_{\Gamma(\eta_+)}f(x)\,\frac{e^{2\pi ix}}{1-e^{2\pi ix}}\,dx+\int_{\Gamma(-\eta_-)}f(x)\,\frac{e^{-2\pi ix}}{1-e^{-2\pi ix}}\,dx .
\]
\end{lemma}

\begin{proof}
The function $1/(e^{2\pi ix}-1)$ has simple poles at the integers with the residue $1/(2\pi i)$. For an integer $J\ge1$ apply the residue theorem to the region between $\Gamma(-\eta_-)$ and $\Gamma(\eta_+)$ to the left of $\re x=J+\frac12$:
\[
\sum_{j=1}^{J}f(j)=\int_{\Gamma(-\eta_-)}\frac{f\,dx}{e^{2\pi ix}-1}-\int_{\Gamma(\eta_+)}\frac{f\,dx}{e^{2\pi ix}-1}+\int_{J+\frac12-i\eta_-}^{J+\frac12+i\eta_+}\frac{f\,dx}{e^{2\pi ix}-1},
\]
the first two integrals over the parts with $\re x\le J+\frac12$. On $\re x=J+\frac12$ the number $e^{2\pi ix}$ is real and negative, so $|e^{2\pi ix}-1|\ge1$ and the last integral is $O(J^{-2})$. On both paths $e^{2\pi ix}\ne1$ (on the vertical parts it is negative, on the horizontal parts its modulus is not $1$). On $\Gamma(\eta_+)$, $-1/(e^{2\pi ix}-1)=1+e^{2\pi ix}/(1-e^{2\pi ix})$; on $\Gamma(-\eta_-)$, $1/(e^{2\pi ix}-1)=e^{-2\pi ix}/(1-e^{-2\pi ix})$. Let $J\to\infty$. This is the formula with $\eta_0=\eta_+$; the integral of $f$ alone over $\Gamma(\eta_+)$ equals that over $\Gamma(\eta_0)$ by Cauchy's theorem and the decay of $f$.
\end{proof}

\begin{lemma}[Laplace's method with a parameter]\label{lem:laplace}
Let $\delta>0$, let $\Psi$ and $g_0$ be continuous on $[-\delta,\delta]$ and analytic in a neighbourhood of $0$, with $\Psi(0)=\Psi'(0)=0$, $\Psi''(0)=-\beta\ne0$, and let $\kappa>0$ be such that $\re\Psi(v)\le-\kappa v^2$ for real $|v|\le\delta$. For $0<\tau\le\tau_0$ let $g(v,\tau)$ be continuous in $v$ with $|g(v,\tau)-g_0(v)|\le K\tau$. Then, as $\tau\to0^+$,
\[
\int_{-\delta}^{\delta}g(v,\tau)\,e^{\Psi(v)/\tau}\,dv=\Bigl(\frac{2\pi\tau}{\beta}\Bigr)^{1/2}\bigl(g_0(0)+O(\tau)\bigr),
\]
with the root of positive real part; the constant in $O$ depends on $\delta$, $\kappa$, $K$ and on bounds for $\Psi$ and $g_0$.
\end{lemma}

\begin{proof}
Letting $v\to0$ in the hypothesis, $\re\beta\ge2\kappa$, so $|e^{-\beta v^2/(2\tau)}|\le e^{-\kappa v^2/\tau}$. The part $g-g_0$ contributes at most $K\tau\int e^{-\kappa v^2/\tau}dv=O(\tau^{3/2})$. Let $\epsilon=\tau^{2/5}$. For $\epsilon\le|v|\le\delta$ the integrand is $O(e^{-\kappa\tau^{-1/5}})$. For $|v|\le\epsilon$: $\Psi(v)=-\beta v^2/2+\gamma v^3+O(v^4)$ and $|\gamma v^3/\tau|\le C\tau^{1/5}$, so $e^{\Psi/\tau}=e^{-\beta v^2/(2\tau)}(1+\gamma v^3/\tau+O(v^4/\tau+v^6/\tau^2))$, and $g_0(v)=g_0(0)+g_0'(0)v+O(v^2)$. The terms $g_0'(0)v$ and $g_0(0)\gamma v^3/\tau$ are odd and integrate to $0$ against the even function $e^{-\beta v^2/(2\tau)}$; the others give $O(\tau^{3/2})$; and $\int_{-\epsilon}^{\epsilon}e^{-\beta v^2/(2\tau)}dv=(2\pi\tau/\beta)^{1/2}+O(e^{-\kappa\tau^{-1/5}})$.
\end{proof}

\section{The saddle and three inequalities}\label{sec:saddle}

\begin{lemma}\label{lem:saddle}
Let $0\le\alpha\le\frac12$.

\textup{(a)} \emph{The saddle.} For $\alpha<\frac12$ the equation \eqref{eq:shape} has exactly one root with $|w|<1$. With $X^*=s^*+iy^*=-\log w$: $s^*>0$, $0\le y^*<2\pi/3$, $y^*>0$ for $\alpha>0$, and $V_\alpha'(X^*)=0$, $V_\alpha''(X^*)=-(1+2w)/(1+w)$. At $\alpha=0$: $w=1/\varphi$ with the golden ratio $\varphi$, and $X^*=\log\varphi$. For $\alpha=\frac12$ put $w=e^{-2\pi i/3}$, $X^*=2\pi i/3$ (the limit); then $V_\alpha'(X^*)=0$ as well.

\textup{(b)} \emph{The value.} $R(\alpha)=\re V_\alpha(X^*)$ is continuous on $[0,\frac12]$ and strictly decreasing, with $R(0)=\pi^2/60$ and $R(\frac12)=-\pi^2/3$.

\textup{(c)} \emph{Concave along horizontal lines.} For $s\ge0$ and $|y|\le2\pi/3$: $\partial^2\Phi/\partial s^2=\re V_\alpha''(s+iy)\le-2+2/\sqrt3<-\frac45$.

\textup{(d)} \emph{The vertical direction.} For $s\ge0$ and $|y|<\pi$: $\Phi(s+iy)\le U(s)-2\pi\alpha y+\frac34y^2$, with equality at $s=0$, where $U(0)=0$.

\textup{(e)} \emph{The real axis.} For $s\ge0$: $U(s)\le\pi^2/60$, $U(s)\le s\log2$ and $U(s)\le\pi^2/12-s^2/2$.
\end{lemma}

\begin{proof}
(a) The product of the two roots is $-e^{-2\pi i\alpha}$, of modulus $1$. If both have modulus $1$, then $|w|=|1+w|=1$, so $w=e^{\pm2\pi i/3}$ and $w^2+w=-1$, $\alpha=\frac12$. So for $\alpha<\frac12$ exactly one root has $|w|<1$, and $s^*=-\log|w|>0$. For this root $|1+w|=1/|w|>1$. A point $w=\lambda e^{i\theta}$ with $0<\lambda\le1$ and $2\pi/3\le|\theta|\le\pi$ has $|1+w|^2=1+\lambda^2+2\lambda\cos\theta\le1-\lambda(1-\lambda)\le1$; so $|\arg w|<2\pi/3$. If $w$ is real, then $0<w<1$ and $w^2+w=1$, so $\alpha=0$ and $w=1/\varphi$. The root is simple ($|1+2w|\ge2|1+w|-1>1$) and depends continuously on $\alpha$, so $\im w$ has one sign on $0<\alpha<\frac12$; at $\alpha=0$, $dw/d\alpha=-2\pi i/(1+2w)$ has negative imaginary part, so $\im w<0$ and $y^*=-\arg w>0$. Next, $V_\alpha'(X)=2\pi i\alpha-X+\log(1+e^{-X})$ and $V_\alpha''(X)=-(1+2e^{-X})/(1+e^{-X})$. At $X^*$: $V_\alpha'=2\pi i\alpha+\log w+\log(1+w)$. The arguments of $w$ and of $1+w$ have the sign of $\im w\le0$ and lie in $(-2\pi/3,0]$ and $(-\pi/2,0]$, so $\log w+\log(1+w)$ has its imaginary part in $(-7\pi/6,0]$ and is a logarithm of $e^{-2\pi i\alpha}$; with $-2\pi\alpha\in(-\pi,0]$ it is $-2\pi i\alpha$. So $V_\alpha'(X^*)=0$, and
\begin{equation}\label{eq:args}
\arg w+\arg(1+w)=-2\pi\alpha .
\end{equation}
At $\alpha=\frac12$: $\log w+\log(1+w)=-2\pi i/3-\pi i/3=-\pi i$.

(b) Continuity at $\frac12$: the root tends to $e^{-2\pi i/3}$. For $0<\alpha<\frac12$, by $V_\alpha'(X^*)=0$: $dR/d\alpha=\re(\partial V_\alpha/\partial\alpha)(X^*)=\re(2\pi iX^*)=-2\pi y^*<0$. $R(0)=U(\log\varphi)=-\frac12\log^2\varphi+\Li(-1/\varphi)+\pi^2/12=\pi^2/60$ by the classical value $\Li(-1/\varphi)=-\pi^2/15+\frac12\log^2\varphi$. At $\alpha=\frac12$, with $\re\Li(e^{i\theta})=\pi^2/6-\theta(2\pi-\theta)/4$ for $0\le\theta\le2\pi$ at $\theta=\pi/3$: $R=\re[\pi i\cdot(2\pi i/3)+2\pi^2/9+\Li(e^{i\pi/3})+\pi^2/12]=-2\pi^2/3+2\pi^2/9+\pi^2/36+\pi^2/12=-\pi^2/3$.

(c) $\partial^2\Phi/\partial s^2=\re V_\alpha''=-2+\re(1/(1+e^{-X}))$. The point $e^{-X}$ lies in the sector $\{|\arg|\le2\pi/3,\ \text{modulus}\le1\}$, whose distance from $-1$ is $\sin(\pi/3)$; so $|1/(1+e^{-X})|\le2/\sqrt3$.

(d) $\partial\Phi/\partial y=-\im V_\alpha'=-2\pi\alpha+y-\arg(1+\lambda e^{-iy})$ with $\lambda=e^{-s}\le1$. For $0\le y<\pi$, $1+\lambda e^{-iy}=(1-\lambda)+\lambda(1+e^{-iy})$ is a combination with non-negative coefficients of $1$ and of $1+e^{-iy}$, whose argument is $-y/2$; so $-y/2\le\arg(1+\lambda e^{-iy})\le0$, and by symmetry $0\le\arg\le|y|/2$ for $-\pi<y\le0$, with $\arg=-y/2$ at $\lambda=1$. So $\partial\Phi/\partial y\le-2\pi\alpha+\frac32y$ for $y\ge0$ and $\partial\Phi/\partial y\ge-2\pi\alpha+\frac32y$ for $y\le0$; integrating from $0$ to $y$ in both cases, $\Phi(s+iy)\le\Phi(s)-2\pi\alpha y+\frac34y^2$, and $\Phi(s)=U(s)$ for real $s$. At $s=0$ all steps are equalities, and $U(0)=\Li(-1)+\pi^2/12=0$.

(e) $U'(s)=-s+\log(1+e^{-s})$, $U''(s)<0$, and $U'(\log\varphi)=-\log\varphi+\log(1+1/\varphi)=0$; so the maximum of $U$ on $s\ge0$ is $U(\log\varphi)=\pi^2/60$. $U(0)=0$ and $U'(0)=\log2$ give $U(s)\le s\log2$ by concavity. $\Li(-e^{-s})\le0$ gives the last bound.
\end{proof}

By (b), $R$ has exactly one zero $a_0$ in $(0,\frac12)$; numerically $a_0=0.1073658418$. The function $R$ is extended to $[-\frac12,0)$ as an even function; this agrees with \eqref{eq:saddle}, because $\alpha\mapsto-\alpha$ replaces $w$, $X^*$ and $V_\alpha(X^*)$ by their complex conjugates.

\section{Proof of Theorem \ref{thm:odd}}\label{sec:proofodd}

$F(\bar z;\bar q)$ is the complex conjugate of $F(z;q)$; this exchanges $(a,h,\alpha)$ with $(-a,-h,-\alpha)$, and $w$, $X^*$, $y$, $\beta$, $A$, $\fg$, $V_\alpha(X^*)$ with their conjugates. So let $0\le\alpha\le\frac12$, and $X^*=s^*+iy^*$ as in Lemma \ref{lem:saddle}. The terms with $n<m$ are at most $m\,2^m$ in total. For $n\ge m$, by Lemma \ref{lem:block} (a), $\sum_{n\ge m}=\sum_r\sum_{j\ge1}f_r(j)$. Let $f=\sum_rf_r$ and $y_0=\frac1{10}$. By Lemma \ref{lem:block} (b) with $y_1=2\pi/3$ and Lemma \ref{lem:saddle} (d), (e), for $\re x\ge0$, $|\im x|\le2\pi/(3T)$ and $X=Tx=s+iy$,
\begin{equation}\label{eq:fbound}
|f(x)|\le C\,e^{\Phi(X)/T},\qquad\Phi(s+iy)\le\min\Bigl(\frac{\pi^2}{60},\ \frac{\pi^2}{12}-\frac{s^2}2\Bigr)-2\pi\alpha y+\frac34y^2 .
\end{equation}
So $f$ satisfies the hypotheses of Lemma \ref{lem:sum} with $\eta=2\pi/(3T)$, and with $\eta_0=y^*/T$, $\eta_+=\eta_-=y_0/T$,
\[
\sum_{j\ge1}f(j)=I_0+I_++I_- .
\]

\emph{The main integral $I_0$, horizontal part.} Here $x=(s+iy^*)/T$, $s\ge T/2$, $dx=ds/T$. By Lemma \ref{lem:saddle} (a), $\partial\Phi/\partial s\,(X^*)=\re V_\alpha'(X^*)=0$, and by (c), $\Phi(s+iy^*)\le R(\alpha)-\frac25(s-s^*)^2$ for $s\ge0$. Let first $\alpha<\frac12$, so $s^*>0$, and let $\delta=s^*/2$ and $T\le s^*$. On $|s-s^*|\le\delta$ apply Lemma \ref{lem:laplace} with $v=s-s^*$, $\Psi(v)=V_\alpha(X^*+v)-V_\alpha(X^*)$ (so $\Psi(0)=\Psi'(0)=0$, $\Psi''(0)=-\beta$), $\tau=T$, $\kappa=\frac25$, $g(v,\tau)=\sum_r(\fa_r+\epsilon_r)(X^*+v)$ and $g_0(v)=\sum_r\fa_r(X^*+v)$:
\[
\frac1T\int_{|s-s^*|\le\delta}f\,ds=\frac1T\,e^{V_\alpha(X^*)/T}\Bigl(\frac{2\pi T}{\beta}\Bigr)^{1/2}\Bigl(\sum_r\fa_r(X^*)+O(T)\Bigr),
\]
and $\sum_r\fa_r(X^*)=\fg\,A$.
On $|s-s^*|\ge\delta$: $(1/T)\int|f|\,ds\le(C/T)\,e^{R(\alpha)/T}\int_{|v|\ge\delta}e^{-2v^2/(5T)}dv=e^{R(\alpha)/T}\,O(e^{-c/T})$. For $\alpha=\frac12$: $s^*=0$, $\Phi(s+iy^*)\le-\pi^2/3-\frac25s^2$, and the horizontal part is $O(e^{-c/T})$.

\emph{The main integral, vertical part} (absent for $\alpha=0$). Here $x=\frac12+iy/T$, $0\le y\le y^*$; by \eqref{eq:fbound} and $U(T/2)\le T$, $|f|\le C\,e^{\mu(y)/T}$ with $\mu(y)=-2\pi\alpha y+\frac34y^2$. The function $\mu$ is convex, $\mu(y)\le-\pi\alpha y$ for $0\le y\le y_2:=4\pi\alpha/3$, and $\mu(y^*)=\Phi(iy^*)\le R(\alpha)-\frac25s^{*2}$ by Lemma \ref{lem:saddle} (d), (c). So on $[y_2,y^*]$ (if $y_2<y^*$), $\mu\le\max(\mu(y_2),\mu(y^*))\le\max(-\frac43\pi^2\alpha^2,\ R(\alpha)-\frac25s^{*2})$. Hence, for $\alpha<\frac12$,
\begin{align*}
\frac1T\int_0^{y^*}|f|\,dy&\le\frac CT\int_0^\infty e^{-\pi\alpha y/T}dy+\frac CT\Bigl(e^{-4\pi^2\alpha^2/(3T)}+e^{(R(\alpha)-2s^{*2}/5)/T}\Bigr)\\
&=O(1)+e^{R(\alpha)/T}\,O(e^{-c/T}).
\end{align*}
For $\alpha=\frac12$: $y^*=2\pi/3\le y_2$, so $\mu\le-\pi y/2$ on the whole segment, and the part is $O(1)$.

\emph{The kernel integral $I_+$.} On the vertical part $x=\frac12+i\eta'$, $0\le\eta'\le y_0/T$: $e^{2\pi ix}=-e^{-2\pi\eta'}$, so the kernel is at most $e^{-2\pi\eta'}$ in modulus, and by \eqref{eq:fbound}, $|f|\le C\,e^{\mu(\eta'T)/T}\le C\,e^{3\eta'^2T/4}\le C\,e^{3y_0\eta'/4}$; the integral is at most $C\int_0^\infty e^{-(2\pi-3/40)\eta'}d\eta'=O(1)$. On the horizontal part $x=(s+iy_0)/T$: $|e^{2\pi ix}|=e^{-2\pi y_0/T}\le\frac12$, the kernel is at most $2e^{-2\pi y_0/T}$, and by \eqref{eq:fbound} and $\int_0^\infty e^{(\min(\pi^2/60,\,\pi^2/12-s^2/2)-\pi^2/60)/T}ds\le3$ for $T\le1$, the integral is at most $(C/T)\,e^{(-2\pi y_0+\pi^2/60+3y_0^2/4)/T}$; the exponent is $-0.6283+0.1645+0.0075<-0.45$.

\emph{The kernel integral $I_-$.} On the vertical part $x=\frac12-i\eta'$: the kernel is at most $e^{-2\pi\eta'}$, and $|f|\le C\,e^{\mu(-\eta'T)/T}\le C\,e^{(2\pi\alpha+3y_0/4)\eta'}\le C\,e^{(\pi+3/40)\eta'}$; the integral is $O(1)$. On the horizontal part $x=(s-iy_0)/T$ the kernel is at most $2e^{-2\pi y_0/T}$ and $|f|\le C\,e^{(U(s)+2\pi\alpha y_0+3y_0^2/4)/T}$; the integral is at most $(C/T)\,e^{(-2\pi y_0+\pi y_0+\pi^2/60+3y_0^2/4)/T}$, with the exponent $-0.3142+0.1645+0.0075<-0.14$.

Together: $F=(2\pi/(T\beta))^{1/2}\,e^{V_\alpha(X^*)/T}\,(\fg A+O(t))+e^{R(\alpha)/T}\,O(e^{-c/T})+O(1)$ for $\alpha<\frac12$, which is (a) (if $R(\alpha)\le0$ the middle term is $O(1)$; if $R(\alpha)>0$ it is absorbed in the $O(t)$ of the bracket), and $F=O(1)$ for $\alpha=\frac12$. Part (b) follows from (a) and Lemma \ref{lem:saddle} (b): for $R(\alpha)<0$ the first term tends to $0$; for $R(\alpha)=0$ it is $O(t^{-1/2})$; for $R(\alpha)>0$ and $A\ne0$ the $O(1)$ is $O(e^{-c/t})$ times the first term, and $\fg\ne0$. \qed

\section{Proof of Theorem \ref{thm:even}}\label{sec:proofeven}

Let $c_k=|1+\zeta^ke^{-kt}|\le2$. Since $m$ is even, $h$ is odd, so $\zeta^{m/2}=-1$ and $c_k=1-e^{-kt}$ for $k\equiv m/2\pmod m$. Let $\delta>0$ be the minimum of $|1+\zeta^\rho\lambda|$ over $0\le\lambda\le1$ and $1\le\rho\le m$, $\rho\ne m/2$.

\emph{Full blocks.} For $l\ge1$ let $\lambda=e^{-lmt}$ and $B_l=\prod_{\rho=1}^{m}c_{lm+\rho}$. For $\rho\ne m/2$: $c_{lm+\rho}\le|1+\zeta^\rho\lambda|+\lambda(1-e^{-\rho t})\le|1+\zeta^\rho\lambda|\,(1+mt/\delta)$. Since $\prod_{\rho=1}^{m}(1+\zeta^\rho\lambda)=1-\lambda^m$ for even $m$, and the factor with $\rho=m/2$ is $1-\lambda$, we have $\prod_{\rho\ne m/2}|1+\zeta^\rho\lambda|=(1-\lambda^m)/(1-\lambda)$. So
\[
B_l\le\Bigl(1+\frac{mt}\delta\Bigr)^{m-1}\bigl(1-e^{-lm^2t}\bigr)\,\frac{1-e^{-(l+\frac12)mt}}{1-e^{-lmt}}\le\frac32\Bigl(1+\frac{mt}\delta\Bigr)^{m-1}\bigl(1-e^{-lm^2t}\bigr),
\]
by $(1-e^{-c_1v})/(1-e^{-c_2v})\le c_1/c_2$ for $c_1\ge c_2>0$, $v>0$. Let $t_0$ be such that $(1+mt_0/\delta)^{m-1}\le\frac{16}{15}$. Then $B_l\le\frac85\min(1,\,lT)$ with $T=m^2t$.

\emph{The terms with $n\ge m/2$.} Let $n=jm+r$, $0\le r<m$, $n\ge m/2$. The product $\prod_{k\le n}c_k$ contains the factor $c_{m/2}\le mt/2$; the other factors with $k\le m$ and those of the last, incomplete block are at most $2$. So $|(-q;q)_n|\le4^m\,m\,t\,P_j$ with $P_j=\prod_{l=1}^{j-1}B_l$ ($P_0=P_1=1$). Let $L=\lfloor1/(4T)\rfloor$. For $l\le L$, $B_l\le\frac25$. So $P_j\le(\frac25)^{j-1}$ for $j\le L+1$, and $P_j\le(\frac25)^L(\frac85)^{j-1-L}$ for $j>L+1$. With $|q^{n(n+1)/2}|\le e^{-Tj^2/2}$,
\[
\sum_{n\ge m/2}\bigl|z^nq^{n(n+1)/2}(-q;q)_n\bigr|\le4^m\,m^2\,t\,\Bigl(1+\sum_{j\ge1}\bigl(\tfrac25\bigr)^{j-1}+\bigl(\tfrac25\bigr)^{L}\sum_{j\ge0}\bigl(\tfrac85\bigr)^{j}e^{-Tj^2/2}\Bigr).
\]
Now $(\frac85)^je^{-Tj^2/2}=e^{(\log\frac85)^2/(2T)}\,e^{-T(j-j_0)^2/2}$ with $j_0=\log(\frac85)/T$, so the last sum is at most $e^{0.1105/T}\,(2+(2\pi/T)^{1/2})$, and $(\frac25)^L\le\frac52\,e^{-0.229/T}$. The bracket is bounded for $T\le1$.

\emph{The terms with $n<m/2$} are finitely many smooth functions of $t$, each within $C\,t$ of its value at $t=0$. \qed

\section{The bounded term}\label{sec:bounded}

Where $F(z;\zeta e^{-t})$ is bounded it has a limit, and the limit is a finite sum. Let
\[
F_{[m]}(z;\zeta)=\sum_{n=0}^{m-1}z^n\,\zeta^{n(n+1)/2}\,(-\zeta;\zeta)_n,
\]
the first $m$ terms of the series at $q=\zeta$, and for $|q|<1$, $z\ne0$,
\[
f_1(z;q)=\sum_{n\ge0}\frac{z^{-n}\,q^{n^2+n}}{(-q;q)_n} .
\]
So $f_1(1;q)$ and $f_1(q;q)$ are Ramanujan's fifth-order mock theta functions $f_1(q)$ and $f_0(q)$, and
\[
B(z;q)=F(z;q)+\frac1{2z}\,f_1(z;q)=\sum_{n\in\Z}z^n\,q^{n(n+1)/2}\,(-q;q)_n
\]
is the bilateral series: with $(-q;q)_{-k-1}=q^{k(k+1)/2}/(2\,(-q;q)_k)$ the term of $n=-k-1$ is $z^{-k-1}q^{k^2+k}/(2(-q;q)_k)$.

\begin{lemma}[the partner at a root of odd order]\label{lem:partner}
Let $m$ be odd and $|z|=1$.

\textup{(a)} The series $f_1(z;\zeta)=\sum_{n\ge0}z^{-n}\zeta^{n^2+n}/(-\zeta;\zeta)_n$ converges absolutely; from one block of $m$ terms to the next it is multiplied by $1/(2z^m)$; and
\[
\frac1{2z}\,f_1(z;\zeta)=\frac{F_{[m]}(z;\zeta)}{2z^m-1}.
\]

\textup{(b)} $f_1(z;\zeta e^{-t})=f_1(z;\zeta)+O(t)$ as $t\to0^+$.
\end{lemma}

\begin{proof}
(a) Since $m$ is odd, $\prod_{k=1}^m(1+\zeta^k)=1-(-1)^m=2$. Hence $(-\zeta;\zeta)_{n+m}=2\,(-\zeta;\zeta)_n$, while $(n+m)^2+(n+m)\equiv n^2+n\pmod m$; so the term of $n+m$ is $1/(2z^m)$ times the term of $n$, and
\[
f_1(z;\zeta)=\frac{2z^m}{2z^m-1}\sum_{n=0}^{m-1}\frac{z^{-n}\zeta^{n^2+n}}{(-\zeta;\zeta)_n}.
\]
Since $(-\zeta;\zeta)_{m-1}=(-\zeta;\zeta)_m/(1+\zeta^m)=1$, we have $(-\zeta;\zeta)_{m-1-n}=1/\prod_{j=1}^n(1+\zeta^{-j})=\zeta^{n(n+1)/2}/(-\zeta;\zeta)_n$ for $0\le n\le m-1$; and $(m-1-n)(m-n)/2\equiv n(n+1)/2\pmod m$, because $m$ is odd. Replacing $n$ by $m-1-n$ in $F_{[m]}$,
\[
F_{[m]}(z;\zeta)=\sum_{n=0}^{m-1}z^{m-1-n}\,\zeta^{n(n+1)/2}\,\frac{\zeta^{n(n+1)/2}}{(-\zeta;\zeta)_n}=z^{m-1}\sum_{n=0}^{m-1}\frac{z^{-n}\zeta^{n^2+n}}{(-\zeta;\zeta)_n},
\]
and so $f_1(z;\zeta)=2z\,F_{[m]}(z;\zeta)/(2z^m-1)$.

(b) Let $u_n(t)=z^{-n}\zeta^{n^2+n}e^{-t(n^2+n)}/(-q;q)_n$ with $q=\zeta e^{-t}$, and let $n=Jm+r$ with $0\le r<m$. Let $\delta_m>0$ be the minimum of $|1+\zeta^k\lambda|$ over $0\le\lambda\le1$ and all $k$ (positive since $m$ is odd). In the block $j<J$, with $\lambda_j=e^{-(jm+1)t}$, each factor $1+\zeta^\rho e^{-(jm+\rho)t}$ differs from $1+\zeta^\rho\lambda_j$ by at most $mt$, and $\prod_{\rho=1}^m(1+\zeta^\rho\lambda_j)=1+\lambda_j^m$; so the product of the block has modulus at least $(1+\lambda_j^m)(1-m^2t/\delta_m)$. Let $t_0$ be such that $1-m^2t_0/\delta_m\ge\frac78$. If $e^{-Jm^2t}\ge\frac12$, then $\lambda_j^m\ge\frac12$ for all $j<J$, so $|(-q;q)_{Jm}|\ge(\frac{21}{16})^J$ and $|u_n(t)|\le C\,(\frac{16}{21})^J$. If $e^{-Jm^2t}<\frac12$, then $e^{-t(n^2+n)}\le e^{-J^2m^2t}<2^{-J}$ and $|(-q;q)_{Jm}|\ge(\frac78)^J$, so $|u_n(t)|\le C\,(\frac47)^J$. Thus $|u_n(t)|\le C\,\theta^{n/m}$ with $\theta=\frac{16}{21}$, uniformly for $0\le t\le t_0$. For $n\le N_0:=\lfloor t^{-1/3}\rfloor$ we have $n^2t\le1$, $|e^{-t(n^2+n)}-1|\le Cn^2t$ and $|\prod_{k\le n}(1+\zeta^k)/(1+\zeta^ke^{-kt})-1|\le Cn^2t$, hence $|u_n(t)-u_n(0)|\le Cn^2t\,2^{-n/m}$. The sum over $n\le N_0$ is $O(t)$, and the two tails beyond $N_0$ are $O(\theta^{t^{-1/3}/m})=O(t)$.
\end{proof}

At $z=1$ the lemma is in print: since $\psi_1(q)-B(1;q)=-\frac12f_1(q)$, it says that $\psi_1-B(1;\cdot)$ tends to $-\frac12f_1(1;\zeta)=-F_{[m]}(1;\zeta)$ along the radius, which is \cite[Theorem 1.2 (a)]{BKLMR} (there the constant is written as $-\frac12-\sum_{n=1}^{m}\zeta^{n(n+1)}/(-\zeta;\zeta)_n$, which is the same number). Values at a root of unity with a continuous variable, by the same repetition of blocks, are in \cite[Proposition 1.6]{FM} for other series.

\begin{theorem}[the bounded term]\label{thm:bounded}
Let $m$ be odd.

\textup{(a)} For $0<|\alpha|<\frac12$, with the notation of Theorem \ref{thm:odd}, as $t\to0^+$,
\[
F(z;\zeta e^{-t})=\Bigl(\frac{2\pi}{m^2t\,\beta}\Bigr)^{1/2}e^{V_\alpha(X^*)/(m^2t)}\,\bigl(\fg\,A+O(t)\bigr)+\frac{F_{[m]}(z;\zeta)}{1-2z^m}+O(t).
\]
For $\alpha=\frac12$, that is $z^m=-1$: $F(z;\zeta e^{-t})=\frac13\,F_{[m]}(z;\zeta)+O(t)$.

\textup{(b)} Hence, for $a_0<|\alpha|\le\frac12$,
\[
F(z;\zeta e^{-t})=\frac{F_{[m]}(z;\zeta)}{1-2z^m}+O(t)=-\frac1{2z}\,f_1(z;\zeta)+O(t),\qquad B(z;\zeta e^{-t})=O(t).
\]
\end{theorem}

So on the arcs where $F$ is bounded, its radial limit is the first $m$ terms of the series at the root of unity, where the series itself diverges, divided by $1-2z^m$; this is minus the value of the other half of the bilateral series, which converges there; and the bilateral series tends to $0$ along the radius. The constant $\frac13$ at $z^m=-1$ is the one of the sign twist $\psi_1^*=F(-1;\cdot)$ of \cite{I}.

\begin{proof}
By conjugation let $0<\alpha\le\frac12$. In the proof of Theorem \ref{thm:odd},
\[
F(z;\zeta e^{-t})=\sum_{r=0}^{m-1}f_r(0)+I_0+I_++I_-,
\]
and each of the three integrals has a vertical and a horizontal part. The finite sum is $F_{[m]}(z;\zeta e^{-t})=F_{[m]}(z;\zeta)+O(t)$. The horizontal parts of $I_\pm$ are $O(e^{-c/T})$, and the horizontal part of $I_0$ is the saddle term of (a) up to $e^{R(\alpha)/T}O(e^{-c/T})$, or $O(e^{-c/T})$ for $\alpha=\frac12$. It remains to show that the three vertical parts together are
\begin{equation}\label{eq:vertical}
\frac{2z^m}{1-2z^m}\,F_{[m]}(z;\zeta)+O(t)+e^{R(\alpha)/T}\,O(e^{-c/T}).
\end{equation}

\emph{The linear model.} Let $\lambda=\log2+2\pi i\alpha$, so $e^\lambda=2z^m$, $\re\lambda=\log2$, $0<\im\lambda\le\pi$, and let $f_{\mathrm{lin}}(x)=F_{[m]}(z;\zeta)\,e^{\lambda x}$. The functions $V_\alpha$ and $\fa_r$ are analytic on $|X|\le\frac25$, with $V_\alpha(0)=0$ and $V_\alpha'(0)=2\pi i\alpha+\log2=\lambda$, and $\sum_r\fa_r(0)=F_{[m]}(z;\zeta)$, since $\fg(1)=1$. So on $|X|\le\frac25$
\[
|V_\alpha(X)-\lambda X|\le C|X|^2,\qquad\Bigl|\sum_r\fa_r(X)-F_{[m]}(z;\zeta)\Bigr|\le C|X| .
\]
On a vertical segment $x=\frac12+i\eta'$ we have $X=Tx=\frac T2+iy$ with $y=T\eta'$, so $|X|^2=T^2(\frac14+\eta'^2)$. By Lemma \ref{lem:block} (b) and $|e^{A}-e^{B}|\le|A-B|\,e^{\max(\re A,\re B)}$, for $|y|\le\frac15$ and small $T$,
\begin{equation}\label{eq:diff}
|f(x)-f_{\mathrm{lin}}(x)|\le C\,T\,(1+\eta'^2)\,e^{M(\eta')},\qquad M(\eta')=\max\bigl(\re V_\alpha(Tx)/T,\ \re\lambda x\bigr).
\end{equation}
By Lemma \ref{lem:saddle} (d), (e), $\re V_\alpha(Tx)/T\le\frac12\log2-2\pi\alpha\eta'+\frac34y\eta'$, and $\re\lambda x=\frac12\log2-2\pi\alpha\eta'$.

\emph{The part of $I_0$} ($0\le\eta'\le y^*/T$). Let $y_c=\min(y^*,\pi\alpha,\frac15)$. For $0\le y\le y_c$: $M(\eta')\le\frac12\log2-\frac54\pi\alpha\eta'$, and by \eqref{eq:diff} the integral of $|f-f_{\mathrm{lin}}|$ over $0\le\eta'\le y_c/T$ is $O(T)$. On $y_c\le y\le y^*$ (if $y_c<y^*$) the function $\mu(y)=-2\pi\alpha y+\frac34y^2$ of Section \ref{sec:proofodd} is convex with $\mu(y_c)\le-\frac54\pi\alpha y_c<0$ and $\mu(y^*)\le R(\alpha)-\frac25s^{*2}$, so the integral of $|f|$ there is $O(e^{-c/T})+e^{R(\alpha)/T}O(e^{-c/T})$; and $\int_{y_c/T}^\infty|f_{\mathrm{lin}}|\,d\eta'=O(e^{-2\pi\alpha y_c/T})$. So this part is $\int_{1/2}^{1/2+i\infty}f_{\mathrm{lin}}\,dx$ up to the error of \eqref{eq:vertical}.

\emph{The part of $I_+$} ($0\le\eta'\le y_0/T$, $y_0=\frac1{10}$). The kernel $e^{2\pi ix}/(1-e^{2\pi ix})=-e^{-2\pi\eta'}/(1+e^{-2\pi\eta'})$ has modulus at most $e^{-2\pi\eta'}$, and $M(\eta')\le\frac12\log2+\frac34y_0\eta'$. So the difference is at most $CT\int(1+\eta'^2)e^{-(2\pi-3/40)\eta'}d\eta'=O(T)$, and the part of the integral of $f_{\mathrm{lin}}$ beyond $y_0/T$ is $O(e^{-c/T})$.

\emph{The part of $I_-$} ($x=\frac12-i\eta'$, $0\le\eta'\le y_0/T$). The kernel has modulus at most $e^{-2\pi\eta'}$, and $M\le\frac12\log2+(2\pi\alpha+\frac34y_0)\eta'\le\frac12\log2+(\pi+\frac3{40})\eta'$. The difference is $O(T)$ and the tail $O(e^{-c/T})$ as before.

\emph{The three integrals of the model.} With the kernels expanded in geometric series (the partial sums are bounded by $1$, so the series may be integrated term by term; the integrals converge because $\re(i\lambda)=-2\pi\alpha<0$ and $\re(-i(\lambda-2\pi ik))=2\pi\alpha-2\pi k<0$ for $k\ge1$):
\begin{align*}
\int_{1/2}^{1/2+i\infty}e^{\lambda x}\,dx&=-\frac{e^{\lambda/2}}{\lambda},\\
\int_{1/2}^{1/2+i\infty}e^{\lambda x}\,\frac{e^{2\pi ix}}{1-e^{2\pi ix}}\,dx&=\sum_{k\ge1}\int_{1/2}^{1/2+i\infty}e^{(\lambda+2\pi ik)x}dx=-e^{\lambda/2}\sum_{k\ge1}\frac{(-1)^k}{\lambda+2\pi ik},\\
\int_{1/2}^{1/2-i\infty}e^{\lambda x}\,\frac{e^{-2\pi ix}}{1-e^{-2\pi ix}}\,dx&=\sum_{k\ge1}\int_{1/2}^{1/2-i\infty}e^{(\lambda-2\pi ik)x}dx=-e^{\lambda/2}\sum_{k\ge1}\frac{(-1)^k}{\lambda-2\pi ik}.
\end{align*}
By Euler's partial fractions, $1/\lambda+\sum_{k\ge1}(-1)^k\,2\lambda/(\lambda^2+4\pi^2k^2)=1/(2\sinh(\lambda/2))=e^{\lambda/2}/(e^\lambda-1)$. So the three integrals add up to $-e^\lambda/(e^\lambda-1)=2z^m/(1-2z^m)$, which gives \eqref{eq:vertical}. With the finite sum, $1+2z^m/(1-2z^m)=1/(1-2z^m)$; this is (a), the term $e^{R(\alpha)/T}O(e^{-c/T})$ being absorbed in the bracket if $R(\alpha)>0$ and in $O(t)$ otherwise. At $\alpha=\frac12$: $1/(1-2z^m)=\frac13$.

(b) For $a_0<|\alpha|\le\frac12$, $R(\alpha)<0$ and the saddle term is $O(t)$. The second form and the statement on $B$ are Lemma \ref{lem:partner}.
\end{proof}

\begin{remark}\label{rem:bounded}
(a) The three vertical integrals are the Abel--Plana form of the divergent geometric series $\sum_{j\ge1}(2z^m)^j$: near the root of unity the blocks of the series are to first order a geometric progression with the ratio $2z^m$, and the value given to its sum is $2z^m/(1-2z^m)$.

(b) At $\alpha=0$, that is $z^m=1$, Theorem \ref{thm:bounded} does not apply: the constant of the term $O(t)$ in (a) is not bounded as $\alpha\to0$, and at $\alpha=0$ a term of order $1$ is below the error $O(t)$ of the growing term unless $A=0$.
\end{remark}

\section{The amplitude}\label{sec:amplitude}

In this section $m$ is odd, $|\alpha|<\frac12$, and $w$, $y=w^{1/m}$ are as in \eqref{eq:saddle}; $w'=-1-w$ is the other root of \eqref{eq:shape}. The variable of the polynomials is $\xi$, and it will be $\xi=1/z$. (The letter $T$ with an index denotes a polynomial here; $T=m^2t$ does not occur in this section.)

\subsection{The cyclic system}
Let
\[
c_0=1,\qquad c_{r+1}=c_r\,z\,y\,\zeta^{r+1}\,(1+\zeta^{r+1}y)\quad(r\in\Z),\qquad W_j=\sum_{r\bmod m}c_r\,\zeta^{jr}\quad(j\in\Z/m),
\]
\[
\Omega_j=(zy)^j\,\zeta^{j(j+1)/2}\,W_j\quad(j\in\Z).
\]
The sum $W_j$ is over a period of $c$ (part (a) of the next lemma). By \eqref{eq:A}, $A(h/m;z)=W_0$, and $W_j=A(h/m;z\zeta^j)$ formed with the same $y$.

\begin{lemma}\label{lem:cyclic}
\textup{(a)} $c_{r+m}=c_r$ for all $r$.

\textup{(b)} $W_j=zy\,\zeta^{j+1}\,W_{j+1}+zy^2\,\zeta^{j+2}\,W_{j+2}$ for $j\in\Z/m$, and $W$ is not the zero vector.

\textup{(c)} $\Omega_j=\Omega_{j+1}+z^{-1}\zeta^{-(j+1)}\,\Omega_{j+2}$ and $\Omega_{j+m}=\Omega_j/(1+w)$ for $j\in\Z$; and $(\Omega_0,\Omega_1)\ne(0,0)$.

\textup{(d)} $\Omega'_j=(-z)^j\,\zeta^{-j(j-1)/2}\,\Omega_{1-j}$ satisfies $\Omega'_j=\Omega'_{j+1}+z^{-1}\zeta^{j+1}\,\Omega'_{j+2}$ and $\Omega'_{j+m}=z^mw'\,\Omega'_j=\Omega'_j/(1+w')$.
\end{lemma}

The recurrence in (c) is that of the Rogers--Ramanujan continued fraction at the root of unity $\zeta^{-1}$, with the parameter $1/z$; the one in (d) is the same with $\zeta$ in place of $\zeta^{-1}$, and its factor is the factor of (c) at the other saddle.

\begin{proof}
(a) The product of the factors $zy\,\zeta^k(1+\zeta^ky)$ over $k=r+1,\dots,r+m$ is $(zy)^m\,\zeta^{mr+m(m+1)/2}\prod_{k\bmod m}(1+\zeta^ky)=z^mw\,(1+y^m)=z^mw(1+w)=1$: $(m+1)/2$ is an integer, and $\prod_{k\bmod m}(1+\zeta^ky)=1-(-y)^m=1+y^m$ for odd $m$.

(b) By (a) the sum over a period may be shifted: $W_j=\sum_rc_{r+1}\zeta^{j(r+1)}=\sum_rc_r\zeta^{jr}\cdot\zeta^j\,zy\,\zeta^{r+1}(1+\zeta^{r+1}y)=zy\,\zeta^{j+1}W_{j+1}+zy^2\,\zeta^{j+2}W_{j+2}$. And $W\ne0$ because $c_r=m^{-1}\sum_jW_j\zeta^{-jr}$ and $c_0=1$.

(c) Multiply (b) by $(zy)^j\zeta^{j(j+1)/2}$. Since $j(j+1)/2+j+1=(j+1)(j+2)/2$, the first term is $\Omega_{j+1}$. The second is $z^{j+1}y^{j+2}\zeta^{(j^2+3j+4)/2}W_{j+2}=\Omega_{j+2}\,z^{-1}\zeta^{((j^2+3j+4)-(j+2)(j+3))/2}=z^{-1}\zeta^{-(j+1)}\Omega_{j+2}$. Next, $\Omega_{j+m}/\Omega_j=(zy)^m\zeta^{mj+m(m+1)/2}=z^mw$, and $z^mw(1+w)=1$. The recurrence determines $\Omega_j$ from $\Omega_{j+1},\Omega_{j+2}$ and $\Omega_{j+2}$ from $\Omega_j,\Omega_{j+1}$; so $\Omega_0=\Omega_1=0$ would give $\Omega=0$ and $W=0$.

(d) By (c) at the index $-1-j$: $\Omega_{-1-j}=\Omega_{-j}+z^{-1}\zeta^{j}\,\Omega_{1-j}$, that is $\Omega_{1-j}=z\zeta^{-j}(\Omega_{-1-j}-\Omega_{-j})$. Insert $\Omega_{1-j}=(-z)^{-j}\zeta^{j(j-1)/2}\Omega'_j$, $\Omega_{-j}=(-z)^{-j-1}\zeta^{j(j+1)/2}\Omega'_{j+1}$, $\Omega_{-1-j}=(-z)^{-j-2}\zeta^{(j+1)(j+2)/2}\Omega'_{j+2}$ and multiply by $(-z)^j\zeta^{-j(j-1)/2}$: $\Omega'_j=z\zeta^{-j}(z^{-2}\zeta^{2j+1}\Omega'_{j+2}+z^{-1}\zeta^{j}\Omega'_{j+1})=\Omega'_{j+1}+z^{-1}\zeta^{j+1}\Omega'_{j+2}$. And $\Omega'_{j+m}/\Omega'_j=(-z)^m\zeta^{-mj-m(m-1)/2}(1+w)=-z^m(1+w)=z^mw'$.
\end{proof}

\subsection{Schur's polynomials with a parameter}
For $k\ge-1$ let $S_k,T_k\in\Z[q,\xi]$ be the two solutions of
\[
P_k=P_{k-1}+\xi\,q^{k-1}\,P_{k-2}\quad(k\ge1),\qquad(S_{-1},S_0)=(0,1),\quad(T_{-1},T_0)=(1,0),
\]
and let $\binom nk_q$ be the Gaussian binomial coefficient.

\begin{lemma}\label{lem:schurpoly}
\textup{(a)} $S_k(\xi)=\sum_{i\ge0}\xi^i\,q^{i^2}\binom{k-i}{i}_q$ and $T_k(\xi)=\xi\,S_{k-1}(\xi q)$ for $k\ge0$.

\textup{(b)} $S_kT_{k-1}-S_{k-1}T_k=(-\xi)^k\,q^{k(k-1)/2}$ for $k\ge0$.

\textup{(c)} At $q=\zeta$, a primitive $m$-th root of unity with $m$ odd: $S_m(\xi;\zeta)+T_{m-1}(\xi;\zeta)=1$ identically in $\xi$, and $S_mT_{m-1}-S_{m-1}T_m=-\xi^m$. The polynomial $T_m(\xi;\zeta)/\xi$ has the degree $(m-1)/2$ and the constant term $1$.
\end{lemma}

\begin{proof}
(a) By $\binom ni_q=\binom{n-1}i_q+q^{n-i}\binom{n-1}{i-1}_q$ with $n=k-i$: $\xi^iq^{i^2}\binom{k-i}i_q=\xi^iq^{i^2}\binom{k-1-i}i_q+\xi q^{k-1}\cdot\xi^{i-1}q^{(i-1)^2}\binom{k-2-(i-1)}{i-1}_q$; the sums over $i$ are $S_{k-1}$ and $\xi q^{k-1}S_{k-2}$, and the initial values are $S_0=S_1=1$. The polynomials $\xi S_{k-1}(\xi q)$ satisfy the same recurrence ($\xi q\cdot q^{k-2}=\xi q^{k-1}$) with the values $0$, $\xi$ at $k=0,1$, which are those of $T_k$. (b) The left side $C_k$ satisfies $C_k=-\xi q^{k-1}C_{k-1}$, by the recurrence for the first factors, and $C_0=1$. (c) The coefficient of $\xi^i$ in $S_m$ is $\zeta^{i^2}\binom{m-i}i_\zeta$, in $T_{m-1}$ it is $\zeta^{i^2-i}\binom{m-1-i}{i-1}_\zeta$, both for $1\le i\le(m-1)/2$. From $\binom nk_q=\prod_{l=1}^k(1-q^{n-k+l})/(1-q^l)$: $\binom{m-i}i_\zeta/\binom{m-1-i}{i-1}_\zeta=(1-\zeta^{-i})/(1-\zeta^i)=-\zeta^{-i}$ (the other factors agree, and no denominator vanishes since $i<m$). So the two coefficients cancel; the constant terms are $1$ and $0$. The second identity is (b) at $k=m$: $(-\xi)^m\zeta^{m(m-1)/2}=-\xi^m$. The last statement: in $T_m=\xi S_{m-1}(\xi q)$ the index $i$ of (a) runs to $(m-1)/2$, with the top coefficient $\binom{(m-1)/2}{(m-1)/2}_q=1$.
\end{proof}

The polynomials $S_k$, $T_k$ are the numerators and denominators of the Rogers--Ramanujan continued fraction with a parameter. The first identity of (c) is \cite[Theorem 2.2]{Hu}; both are in \cite[Lemmas 7 and 9]{CN}.

\begin{lemma}[Schur]\label{lem:schur}
Let $m$ be odd, $\zeta=e^{2\pi ih/m}$ with $\gcd(h,m)=1$. Then
\[
S_m(1;\zeta)=\begin{cases}1&m\equiv\pm1\pmod5,\\0&m\equiv\pm2\pmod5,\\\varphi&5\mid m,\ h\equiv\pm1\pmod5,\\-1/\varphi&5\mid m,\ h\equiv\pm2\pmod5,\end{cases}\qquad T_m(1;\zeta)=\begin{cases}\pm\zeta^{k}\text{ for some }k&5\nmid m,\\0&5\mid m.\end{cases}
\]
\end{lemma}

\begin{proof}
At $\xi=1$ the polynomials are Schur's, and by his identities \cite[(29)]{Sch}, in the form of \cite[(3.6)]{GIS} (where $b_k=S_{k-1}$ and $a_k=T_{k-1}$),
\begin{equation}\label{eq:schur}
\begin{aligned}
S_k(1)&=\sum_{n\in\Z}(-1)^n\,q^{n(5n+1)/2}\binom{k}{\lfloor(k-5n)/2\rfloor}_q,\\
T_k(1)&=\sum_{n\in\Z}(-1)^n\,q^{n(5n-3)/2}\binom{k}{\lfloor(k-5n)/2\rfloor+1}_q .
\end{aligned}
\end{equation}
At $q=\zeta$, $\binom mk_\zeta=0$ for $0<k<m$ and $1$ for $k=0,m$. In $S_m(1;\zeta)$ the term $n$ survives only if $\lfloor(m-5n)/2\rfloor\in\{0,m\}$, that is $5n\in\{m,m-1,-m,-m-1\}$. For $m\equiv1$: $n=(m-1)/5$, which is even, and the exponent $n(5n+1)/2=(n/2)\,m$; the term is $1$. For $m\equiv4$: $n=-(m+1)/5$, even, and the term is $1$. For $m\equiv2,3$ there is no term. For $5\mid m$: $n=\pm m/5$, both odd; with $\epsilon=\zeta^{m/5}$ the terms are $-\epsilon^{(m+1)/2}$ and $-\epsilon^{(m-1)/2}$, and $(m\pm1)/2\equiv3,2\pmod5$ because $m\equiv5\pmod{10}$; so $S_m(1;\zeta)=-(\epsilon^2+\epsilon^3)=-2\cos(4\pi h/5)$, which is $\varphi$ for $h\equiv\pm1$ and $-1/\varphi$ for $h\equiv\pm2$. In $T_m(1;\zeta)$ the term $n$ survives only if $\lfloor(m-5n)/2\rfloor\in\{-1,m-1\}$, that is $5n\in\{m+2,m+1,2-m,1-m\}$: exactly one $n$ if $5\nmid m$, none if $5\mid m$.
\end{proof}

These values are Schur's \cite{Sch}; they are tabulated in \cite[Table 1]{BM} (there $P_{m-1}=S_m$ and $Q_{m-1}=T_m$).

\subsection{The amplitude as an eigenvector}
Let $\mathsf M=\mathsf X+\mathsf Y$ on functions on $\Z/m$, with $(\mathsf Xf)_j=zy\,\zeta^{j+1}f_{j+1}$ and $(\mathsf Yf)_j=zy^2\,\zeta^{j+2}f_{j+2}$; Lemma \ref{lem:cyclic} (b) says $\mathsf MW=W$. Let $\tilde c$, $\widetilde W_j=\sum_r\tilde c_r\zeta^{-jr}$ be formed with $\zeta^{-1}$ in place of $\zeta$ and the same $z$, $w$, $y$; so $\widetilde W_0=A(-h/m;z)$ with the same $y$. Let
\[
\mathsf N=\begin{pmatrix}S_m&T_m\\S_{m-1}&T_{m-1}\end{pmatrix}\quad\text{at }q=\zeta,\ \xi=1/z .
\]

\begin{theorem}[the amplitude]\label{thm:amp}
Let $m$ be odd and $|\alpha|<\frac12$.

\textup{(a)} $\mathsf M^m=1$, and the solutions $f$ of $\mathsf Mf=f$ form the line $\C\,W$.

\textup{(b)} $\operatorname{tr}\mathsf N=1$ and $\det\mathsf N=-z^{-m}$; the eigenvalues of $\mathsf N$ are $1+w$ and $-w=1+w'$; and $\mathsf N\binom{\Omega_0}{\Omega_1}=(1+w)\binom{\Omega_0}{\Omega_1}$.

\textup{(c)} $A(h/m;z)=0$ if and only if $T_m(1/z;\zeta)=0$ and $S_m(1/z;\zeta)=-w$. So for each $h/m$ the amplitude vanishes for at most $(m-1)/2$ values of $z$.

\textup{(d)} $W_0\,\widetilde W_0=\dfrac{m\,\bigl(w+S_m(1/z;\zeta)\bigr)}{(1+w)\,z\,y\,(1+y)}$.

\textup{(e)} $W_1$ vanishes if and only if the sum $W_0$ formed with $\zeta^{-1}$, $w'$ and any $m$-th root $y'$ of $w'$ in place of $\zeta$, $w$, $y$ vanishes.
\end{theorem}

The matrix $\mathsf N$, its trace, its determinant and its eigenvalues are known from the theory of the Rogers--Ramanujan continued fraction at roots of unity: the eigenvalue $1+w=\frac12(1+\sqrt{1+4z^{-m}})$ is the square root in Ramanujan's evaluation of the continued fraction with a parameter \cite[Theorem 4.4]{Hu}, and \cite[Lemmas 7--9, Theorem 4]{CN} have the matrix with its eigenvectors. What is added here is that the leading amplitude of $F$ along the radius is the first entry of the eigenvector for $1+w$, and parts (c), (d), (e).

\begin{proof}
(a) $(\mathsf X\mathsf Yf)_j=zy\,\zeta^{j+1}\,zy^2\,\zeta^{j+3}f_{j+3}$ and $(\mathsf Y\mathsf Xf)_j=zy^2\,\zeta^{j+2}\,zy\,\zeta^{j+3}f_{j+3}$, so $\mathsf Y\mathsf X=\zeta\,\mathsf X\mathsf Y$. By the $q$-binomial theorem, $(\mathsf X+\mathsf Y)^d=\sum_k\binom dk_\zeta\mathsf X^{d-k}\mathsf Y^k$, hence $\mathsf M^m=\mathsf X^m+\mathsf Y^m$. Now $(\mathsf X^mf)_j=(zy)^m\zeta^{mj+m(m+1)/2}f_j=z^mw\,f_j$ and $(\mathsf Y^mf)_j=(zy^2)^m\zeta^{m(j+2)+m(m-1)}f_j=z^mw^2f_j$, so $\mathsf M^m=z^m(w+w^2)=1$. Let $\mathsf P=\sum_{d=0}^{m-1}\mathsf M^d$. Then $\mathsf M\mathsf P=\mathsf P$ and $\mathsf P^2=m\mathsf P$, so $\mathsf P/m$ is a projector onto the solutions of $\mathsf Mf=f$, and their dimension is $\operatorname{tr}\mathsf P/m$. We have $(\mathsf X^i\mathsf Y^kf)_j=\kappa\,\zeta^{(i+k)j}f_{j+i+2k}$ with $\kappa$ independent of $j$. Its trace is zero unless $m\mid i+2k$, and then it is $\kappa\sum_j\zeta^{(i+k)j}$, which is zero unless $m\mid i+k$. For $d=i+k$ with $0<d<m$ this fails, so $\operatorname{tr}\mathsf M^d=0$ and $\operatorname{tr}\mathsf P=m$. And $W$ is a nonzero solution.

(b) $P_k=\Omega_{m-k}$ satisfies $P_k=P_{k-1}+z^{-1}\zeta^{k-1}P_{k-2}$ by Lemma \ref{lem:cyclic} (c) ($\zeta^{-(m-k+1)}=\zeta^{k-1}$), with $P_0=\Omega_m$, $P_{-1}=\Omega_{m+1}$. So $\Omega_{m-k}=\Omega_mS_k+\Omega_{m+1}T_k$ for $k\ge-1$, and with $\Omega_m=\Omega_0/(1+w)$, $\Omega_{m+1}=\Omega_1/(1+w)$:
\begin{equation}\label{eq:eigen}
(1+w)\,\Omega_0=S_m\,\Omega_0+T_m\,\Omega_1,\qquad(1+w)\,\Omega_1=S_{m-1}\,\Omega_0+T_{m-1}\,\Omega_1 .
\end{equation}
This is the eigenvector statement, and $(\Omega_0,\Omega_1)\ne0$. Trace and determinant are Lemma \ref{lem:schurpoly} (c). The characteristic polynomial $\Lambda^2-\Lambda-z^{-m}$ has the roots $1+w$ and $-w$, since $(1+w)^2-(1+w)=w^2+w=(-w)^2+w$.

(c) If $W_0=0$, then $\Omega_0=0$ and $\Omega_1\ne0$; the first equation of \eqref{eq:eigen} gives $T_m=0$, the second $T_{m-1}=1+w$, so $S_m=1-T_{m-1}=-w$. Conversely, if $T_m=0$ and $S_m=-w$, the first equation is $(1+2w)\,\Omega_0=0$, and $1+2w\ne0$ (proof of Lemma \ref{lem:saddle} (a)). The bound on the number of zeros is the degree in Lemma \ref{lem:schurpoly} (c).

(d) By (a), $\mathsf P=W\ell^0$ with a row vector $\ell^0$, $\ell^0\mathsf M=\ell^0$, $\ell^0W=m$. Put $\ell_k=\zeta^k\widetilde W_{-k}$. Then $(\ell\mathsf M)_k=\ell_{k-1}\,zy\,\zeta^k+\ell_{k-2}\,zy^2\,\zeta^k=\zeta^k(zy\,\zeta^{k-1}\widetilde W_{1-k}+zy^2\,\zeta^{k-2}\widetilde W_{2-k})=\zeta^k\widetilde W_{-k}$ by Lemma \ref{lem:cyclic} (b) for $\zeta^{-1}$ at the index $-k$. So $\ell\mathsf M=\ell$. The left solutions also form a line (same trace), so $\ell^0=m\,\ell/(\ell W)$ provided $\ell W\ne0$. Now $\ell W=\sum_k\zeta^k\sum_{r,s}\tilde c_rc_s\zeta^{k(r+s)}=m\sum_{s\bmod m}c_s\,\tilde c_{-s-1}$. For $0\le s<m$: $c_s=(zy)^s\zeta^{s(s+1)/2}\prod_{k=1}^s(1+\zeta^ky)$, and from the recurrence of $\tilde c$ backwards, $\tilde c_{-s-1}=\prod_{k=0}^s(zy\,\zeta^k(1+\zeta^ky))^{-1}$. The product is $1/(zy(1+y))$ for every $s$. So $\ell W=m^2/(zy(1+y))\ne0$ and
\[
\mathsf P_{00}=W_0\,\ell^0_0=W_0\,\widetilde W_0\,\frac{zy\,(1+y)}{m}.
\]
On the other side $\mathsf P_{00}=\sum_d(\mathsf M^d)_{00}$. A word $\mathsf X^i\mathsf Y^k$ with $i+k=d<m$ has a diagonal entry only if $m\mid i+2k$, and $0\le i+2k=d+k<2m$, so $i+2k\in\{0,m\}$. For $i+2k=m$ ($k\ge1$, $i=m-2k\ge1$): $(\mathsf X^i\mathsf Y^k)_{00}=z^{m-k}y^m\zeta^e$ with $e=i(i+1)/2+k(i+2)+k(k-1)=m(m+1)/2-mk+k^2\equiv k^2\pmod m$, and its coefficient in $\mathsf M^d$ is $\binom{m-k}k_\zeta$. So $\mathsf P_{00}=1+wz^m\sum_{k\ge1}z^{-k}\zeta^{k^2}\binom{m-k}k_\zeta=1+(S_m(1/z;\zeta)-1)/(1+w)=(w+S_m)/(1+w)$.

(e) By Lemma \ref{lem:cyclic} (d), $\Omega'$ is a nonzero solution of the recurrence of $\zeta^{-1}$ with the factor $1/(1+w')$. The solutions with this factor are, by (b) for $\zeta^{-1}$, the eigenvectors of the matrix $\mathsf N$ of $\zeta^{-1}$ for the eigenvalue $1+w'$, and they form a line because the two eigenvalues differ. The sequence $\Omega$ formed with $(\zeta^{-1},w',y')$ is one of them, by Lemma \ref{lem:cyclic} (a)--(c), whose proofs use only $w^2+w=z^{-m}$ and $y^m=w$. So the two are proportional, with a nonzero factor; and $\Omega'_0=\Omega_1=zy\,\zeta\,W_1$, while the first entry of the other is the sum $W_0$ of the statement.
\end{proof}

\subsection{The point $z=1$}
At $z=1$: $\alpha=0$, $w=1/\varphi$, $y=\varphi^{-1/m}$, $V_0(X^*)=\pi^2/60$, $\beta=\sqrt5/\varphi$, and $F(1;q)=\psi_1(q)$, Ramanujan's fifth-order mock theta function \cite{I}.

\begin{corollary}\label{cor:z1}
Let $m$ be odd, $z=1$, and $A=A(h/m;1)$.

\textup{(a)} $|A|^2=m\,w\,(w+S_m(1;\zeta))/(y(1+y))$, $|\fg|^2=y(1+y)/2$, and so, with Lemma \ref{lem:schur},
\[
|\fg\,A|=\Bigl(\frac m2\Bigr)^{1/2}\cdot\begin{cases}1&m\equiv\pm1\pmod5,\\1/\varphi&m\equiv\pm2\pmod5,\\(\sqrt5/\varphi)^{1/2}&5\mid m,\ h\equiv\pm1\pmod5,\\0&5\mid m,\ h\equiv\pm2\pmod5.\end{cases}
\]

\textup{(b)} $A(h/m;1)=0$ if and only if $5\mid m$ and $h\equiv\pm2\pmod5$. And $A(h/m;\zeta)=0$, for the point $z=\zeta$, if and only if $5\mid m$ and $h\equiv\pm1\pmod5$.

\textup{(c)} For odd $m$, as $t\to0^+$,
\[
\bigl|\psi_1(\zeta e^{-t})\bigr|=\Bigl(\frac{\pi}{mt}\Bigr)^{1/2}e^{\pi^2/(60m^2t)}\,\bigl(\kappa+O(t)\bigr),
\]
with $\kappa=(\varphi/\sqrt5)^{1/2}=0.85065$ for $m\equiv\pm1$, $\kappa=(\varphi/\sqrt5)^{1/2}/\varphi=0.52573$ for $m\equiv\pm2\pmod5$, $\kappa=1$ for $5\mid m$, $h\equiv\pm1$, and $\kappa=0$ for $5\mid m$, $h\equiv\pm2\pmod5$.
\end{corollary}

\begin{proof}
(a) $y$ is real, so $\tilde c_r=\overline{c_r}$ and $\widetilde W_0=\overline{W_0}$; Theorem \ref{thm:amp} (d) with $z=1$ and $1/(1+w)=w$ gives $|A|^2$. In $|\fg|^2=y\prod_{\rho=1}^m|(1+\zeta^\rho y)/(1+\zeta^\rho)|^{2\rho/m-1}$ the factors $\rho$ and $m-\rho$ ($1\le\rho<m$) have equal bases, because $y$ is real, and opposite exponents; the factor $\rho=m$ is $(1+y)/2$. The values: $w(w+1)=1$; $w\cdot w$; $w(w+\varphi)=w^2+1=\sqrt5\,w$; $w(w-1/\varphi)=0$.

(b) The first statement is (a). For the second: at $z=1$ the point $z\zeta$ of $W_1=A(h/m;\zeta)$ has the same $z^m$, $w$ and $y$. By Theorem \ref{thm:amp} (e), $W_1=0$ if and only if the sum $W_0$ formed with $(\zeta^{-1},w')$ vanishes, $w'=-\varphi$. The proof of Theorem \ref{thm:amp} (c) uses $w$ only through \eqref{eq:eigen} and $1+2w\ne0$, so it applies to $(\zeta^{-1},w')$: that sum vanishes if and only if $T_m(1;\zeta^{-1})=0$ and $S_m(1;\zeta^{-1})=-w'=\varphi$, that is $5\mid m$ and $h\equiv\pm1$, by Lemma \ref{lem:schur}.

(c) Theorem \ref{thm:odd} (a) at $z=1$ with (a): $(2\pi/(m^2t\beta))^{1/2}(m/2)^{1/2}=(\pi/(mt))^{1/2}(\varphi/\sqrt5)^{1/2}$, times $1$, $1/\varphi$, $(\sqrt5/\varphi)^{1/2}$, $0$; the term $O(1)$ of the theorem is absorbed in $O(t)$ times the growing factor.
\end{proof}

\begin{remark}\label{rem:amp}
(a) \emph{The cusps.} Corollary \ref{cor:z1} (c) is the behaviour of the mock theta function $\psi_1$ at the cusps with odd denominator: the numbers $\kappa$ are $|c_{h/m}|$ for the entries $c_{h/m}$ of the Rogers--Ramanujan representation of the modular group that the transformation law of $\psi_1$ \cite[Theorem 2.6]{I} gives there, $\frac2{\sqrt5}\sin\frac{2\pi}5$, $\frac2{\sqrt5}\sin\frac\pi5$, $1$, $0$. Here they come from Schur's evaluation and a finite computation, without the transformation law. For $\kappa=0$ the corollary says only $\psi_1(\zeta e^{-t})=O(t^{1/2}e^{\pi^2/(60m^2t)})$; that $\psi_1$ is bounded there follows from the transformation law (repository, addendum v233).

(b) \emph{Other zeros.} Theorem \ref{thm:amp} (c) bounds the number of zeros of $A(h/m;\cdot)$. On the unit circle, with $|\alpha|<\frac12$, we know no zeros besides those of Corollary \ref{cor:z1} (b). That there are none is proved in the repository (addendum v246) for every odd prime power $m$, for $m=3p^a$ and $5p^a$ with a prime $p\ge7$, and by an exact computation for every odd $m\le501$; it is not part of this paper, and for general odd $m$ it is open.

(c) \emph{At a zero.} A zero of the amplitude does not by itself make $F$ bounded: at $z=\zeta$, $5\mid m$, $h\equiv\pm1$, with $z$ fixed, $|F(\zeta;\zeta e^{-t})|$ grows like $t^{1/2}e^{\pi^2/(60m^2t)}$ (repository, addenda v237, v241). This too is outside this paper.
\end{remark}

\section{The root $e^{2\pi i/X}$ through the exact formula}\label{sec:state}

The results so far do not use \cite{I}. In this section the root is $\zeta=e^{2\pi i/X}$ with an odd integer $X\ge3$ (so $h=1$ and $m=X$), and the exact formula of \cite{I} is brought to it. This gives the odd counterpart of the finite formula \cite[Theorem 2.4]{I} and of the volume rule \cite[Theorem 2.5]{I}, and it expresses the radial limit of Theorem \ref{thm:bounded} by state integrals.

\subsection{Notation of \cite{I}}
For $x$ in the upper half-plane: $q=e^{2\pi ix}$, $b=x^{1/2}$, $p=e^{-\pi i/x}$, $z=e^{2\pi ia}$ with $a\in\C$, $T=e^{\pi i(2a-1)/x}$; $I(u)$ and $J(u)$ are the state integral and the kernel integral \cite[(2.2)]{I}, $P$ is the factor \cite[(2.3)]{I}, and $\cW(T;p)=\sum_{k\ge0}(-T)^kp^{k^2+k}(p;p^2)_k$ is the dual series. The exact formula \cite[Theorem 2.1]{I} is
\begin{equation}\label{eq:exact}
F(z;q)=i\,P\,e^{-\pi ia}\Bigl[J(a/b)-I\bigl((a-1)/b\bigr)\,\cW(T;p)+p\,T\,I(a/b)\,\cW(p^2T;p)\Bigr]\qquad(x\in\mathbb H,\ a\in\C).
\end{equation}
For real $x$ with $0<x\le\frac23$ the integrals are defined with Faddeev's function at real $b$ \cite[Section 5]{I}, and $|P|=(2x)^{-1/2}$. On the path $x=1/X+i\epsilon$, $\epsilon>0$, we have $q=\zeta e^{-2\pi\epsilon}$: this is the radius of Section \ref{sec:setting} with $t=2\pi\epsilon$. (The letter $t$ of \cite{I} is $-2\pi ix$; it is not used here.)

\begin{lemma}\label{lem:cont}
Let $x_0$ be real with $0<x_0\le\frac23$, and let $u(x)$ be a bounded continuous complex function near $x_0$. As $x\to x_0$ inside the range of \cite[Section 5]{I} (which contains the points $1/X+i\epsilon$ with small $\epsilon\ge0$ for every integer $X\ge2$), $I(u(x))$ and $J(u(x))$ tend to the integrals at $x_0$ with $u(x_0)$. At a fixed real $x$ in this range, $I(u)$ and $J(u)$ are entire functions of $u$.
\end{lemma}

\begin{proof}
For real $u=a'/b$, and for $J$ with $u=a/b$, $0\le a\le1$, the first statement is \cite[Lemma 10.3]{I}. Its proof bounds the integrands on the line $y=r\,e^{-i\delta}$ by an integrable function that does not depend on $x$: $|e^{-\pi iy^2}|=e^{-\pi r^2\sin2\delta}$, $1/|\Phi_b(y)|\le C\,e^{C|r|}$, and (the case $a=0$ there) $|1/(1+e^{2\pi y/b})|\le C$. The factor $e^{2\pi uy}$ has modulus at most $e^{2\pi|u|\,|r|}$, for complex $u$ as well. So for $u$ in a bounded set the integrands of $I(u)$ and $J(u)$ are at most $C'e^{C'|r|-\pi r^2\sin2\delta}$, uniformly in $x$; dominated convergence gives the first statement, and the second follows because the integrands are entire in $u$.
\end{proof}

\subsection{The finite formula at odd order}

\begin{theorem}\label{thm:finite}
Let $X\ge3$ be odd, $x=1/X$, $b=X^{-1/2}$, $\zeta=e^{2\pi i/X}$. For every $a\in\C$, with $z=e^{2\pi ia}$,
\[
F_{[X]}(z;\zeta)=i\,P\,e^{-\pi ia}\Bigl[(1-2z^X)\,J(a/b)-I\bigl((a-1)/b\bigr)+z^X\,I(a/b)\Bigr].
\]
\end{theorem}

For even $X$ the formula of \cite[Theorem 2.4]{I} is the same with the first $X/2$ terms on the left and without the factor $1-2z^X$. The two cases differ in the values of the dual series at the root: $1$ for even $X$, where $p\to1$, and $1/(1-2z^X)$ for odd $X$, where $p\to-1$.

\begin{proof}
\emph{The block ratio.} The term $\tau_n(z)=z^n\zeta^{n(n+1)/2}(-\zeta;\zeta)_n$ satisfies $\tau_{n+X}=2z^X\tau_n$: $\prod_{i=1}^X(1+\zeta^{n+i})=2$ and $(n+X)(n+X+1)/2-n(n+1)/2=Xn+X(X+1)/2\equiv0\pmod X$. So $\sum_n\tau_n(z)=F_{[X]}(z;\zeta)/(1-2z^X)$ for $|2z^X|<1$.

\emph{A range of $a$.} Fix $a$ with $|2z^X|<1$, that is $\im a>\log2/(2\pi X)$, and let $x=1/X+i\epsilon$, $\epsilon\to0^+$, in \eqref{eq:exact}.

On the left, with $n=kX+r$, $0\le r<X$, and $\lambda_j=e^{-2\pi\epsilon jX}$: $(-q;q)_n$ is the product of the blocks $\prod_{i=1}^X(1+\zeta^i\lambda_je^{-2\pi\epsilon i})$, $j<k$, and of $r$ more factors. As in the proof of Lemma \ref{lem:partner} (b), each factor differs from $1+\zeta^i\lambda_j$ by at most $2\pi\epsilon X$, these have modulus at least $\delta_X>0$, and $\prod_i(1+\zeta^i\lambda_j)=1+\lambda_j^X$ has modulus at most $2$. So the term of $n$ is at most $2^X\vartheta^k$ in modulus, with $\vartheta=2|z|^X(1+2\pi\epsilon X/\delta_X)^X<1$ for small $\epsilon$. By dominated convergence $F(z;q)\to\sum_n\tau_n(z)=F_{[X]}(z;\zeta)/(1-2z^X)$.

On the right, $p\to e^{-\pi iX}=-1$ with $|p|<1$, $T\to e^{\pi i(2a-1)X}=-z^X$, and $pT=e^{2\pi i(a-1)/x}\to z^X$. The terms of $\cW(T;p)$ and of $\cW(p^2T;p)$ are at most $(2|T|)^k$ in modulus, since $|(p;p^2)_k|\le2^k$ and $|p^2T|\le|T|$, and $|T|\to|z|^X<\frac12$. Term by term, $(-T)^k\to z^{kX}$, $p^{k^2+k}\to1$ and $(p;p^2)_k\to2^k$. So both dual series tend to $\sum_k(2z^X)^k=1/(1-2z^X)$. The factor $P$ is continuous, and the three integrals tend to their values at $x=1/X$ by Lemma \ref{lem:cont}. Hence
\[
\frac{F_{[X]}(z;\zeta)}{1-2z^X}=i\,P\,e^{-\pi ia}\Bigl[J(a/b)-\frac{I((a-1)/b)-z^X\,I(a/b)}{1-2z^X}\Bigr]\qquad\text{at }x=1/X,
\]
which is the claim, for $\im a>\log2/(2\pi X)$.

\emph{All $a$.} Both sides of the claim are entire functions of $a$: the left side is a polynomial in $z$, and on the right the integrals are entire by Lemma \ref{lem:cont}. So the identity holds for all $a\in\C$.
\end{proof}

\begin{corollary}[the radial limit as state integrals]\label{cor:radial}
Let $X\ge3$ be odd, $a$ real, and $a_0<|\alpha|\le\frac12$ for $z^X=e^{2\pi i\alpha}$. Then
\[
\lim_{t\to0^+}F(z;\zeta e^{-t})=\frac{F_{[X]}(z;\zeta)}{1-2z^X}=i\,P\,e^{-\pi ia}\Bigl[J(a/b)-\frac{I((a-1)/b)-z^X\,I(a/b)}{1-2z^X}\Bigr],
\]
with $P$, $b$ and the integrals at $x=1/X$.
\end{corollary}

\begin{proof}
Theorem \ref{thm:bounded} (b) and Theorem \ref{thm:finite}.
\end{proof}

At $z=-1$, where $1-2z^X=3$, this is the formula for the sign twist $\psi_1^*$ at the odd roots of unity, with its factor $\frac13$.

\subsection{The state integrals along $a+\Z$}

\begin{lemma}\label{lem:shift}
Let $X\ge3$ be odd, $x=1/X$, $a\in\C$, and $I_n=I((a+n)/b)$ for $n\in\Z$.

\textup{(a)} $I_{n-1}+z^X\,I_n=z^X\,I_{n+1}$. (For even $X$ the sign of the second term is the opposite one.)

\textup{(b)} Let $a$ be real with $|\alpha|<\frac12$, and $w$ as in \eqref{eq:shape} for $m=X$. Then $I_n=\mathcal A\,(1+w)^n+\mathcal B\,(-w)^n$ for all $n$, with numbers $\mathcal A$, $\mathcal B$ that depend on $a$ and $X$, and
\begin{equation}\label{eq:cX}
c_X(a):=-I\bigl((a-1)/b\bigr)+z^X\,w\,I(a/b)=\frac1w\,I(a/b)-z^X\,I\bigl((a+1)/b\bigr)=z^X\,(1+2w)\,\mathcal B .
\end{equation}
\end{lemma}

The numbers $1+w$ and $-w$ are the eigenvalues of the matrix $\mathsf N$ of Theorem \ref{thm:amp}. So $c_X(a)$ measures the part of the sequence $I_n$ in the mode $(-w)^n$, the one that grows as $n\to-\infty$.

\begin{proof}
(a) For $x\in\mathbb H$, by \cite[Proposition 3.3]{I}, $I(u)=p^{-1}e^{2\pi iu/b}[I(u+1/b)+p^{-1}I(u+2/b)]$. Take $u=(a+n-1)/b$ and let $x\to1/X$: $p\to-1$ and $e^{2\pi iu/b}=e^{2\pi i(a+n-1)/x}\to z^X$, and the integrals converge by Lemma \ref{lem:cont}. So $I_{n-1}=-z^X[I_n-I_{n+1}]$.

(b) By (a), $I_{n+1}=I_n+z^{-X}I_{n-1}$. The equation $\Lambda^2=\Lambda+z^{-X}$ has the roots $1+w$ and $-w$ (proof of Theorem \ref{thm:amp} (b)), which are different since $1+2w\ne0$; this gives the two modes. With $z^Xw=1/(1+w)$: $c_X(a)=-\mathcal A/(1+w)+\mathcal B/w+(\mathcal A+\mathcal B)/(1+w)=\mathcal B\,(1+2w)/(w(1+w))=z^X(1+2w)\,\mathcal B$. The second form of $c_X(a)$ follows from (a) at $n=0$: $-I_{-1}=z^XI_0-z^XI_1$ and $z^X(1+w)=1/w$.
\end{proof}

\subsection{The volume rule for the first $X$ terms}
Let $0<a<1$, and let $W$, $\Vol(z)$, $\Pi$ and $\kappa=X\Vol(z)/2\pi$ be as in \cite[Sections 2.4, 2.5]{I}: $W$ is the root of $W^2+W=1/z$ with $\im W>0$, and $|\Pi|=(X/2)^{1/2}|(1+W)/(1+2W)|^{1/2}e^{\kappa}$ at $x=1/X$. (This $W$ belongs to $z$; the root $w$ of \eqref{eq:shape} belongs to $z^X$.)

\begin{theorem}[the volume rule at odd order]\label{thm:volume}
Let $0<a<1$. For odd $X\ge3$,
\[
F_{[X]}(z;e^{2\pi i/X})=\Pi\,(1+\rho_1)+E_J+E_{\mathrm{dec}},
\]
where $|\rho_1|\le C(a)/X$, $|E_J|\le3/(2\sqrt2\,\sin\pi a)$, and $|E_{\mathrm{dec}}|=(X/2)^{1/2}(|W|/|1+2W|)^{1/2}e^{-\kappa}(1+\rho_2)$ with $|\rho_2|\le C'(a)/X$. Hence
\[
\lim_{X\to\infty,\ X\ \mathrm{odd}}\frac1X\,\log\bigl|F_{[X]}(z;e^{2\pi i/X})\bigr|=\frac{\Vol(z)}{2\pi}.
\]
\end{theorem}

\begin{proof}
By Theorem \ref{thm:finite} the left side is $-iPe^{-\pi ia}I((a-1)/b)+iPe^{-\pi ia}(1-2z^X)J(a/b)+iPe^{-\pi ia}z^XI(a/b)$. This is the decomposition in the proof of \cite[Theorem 2.5]{I} with $J$ replaced by $(1-2z^X)J$, and the three estimates used there are stated for real $x$, without a condition on the parity of $1/x$: \cite[Theorem 2.3 (ii)]{I} with \cite[Lemma 10.4]{I} for the first term, \cite[Proposition 9.1]{I} with $|1-2z^X|\le3$ for the second, and \cite[Theorem 2.3 (i)]{I} for the third.
\end{proof}

So the first $X$ terms of the series at the root $e^{2\pi i/X}$ grow with $X$ at the rate of the volume, for odd $X$ as for even $X$ (where the first $X/2$ terms are the whole series). By Corollary \ref{cor:radial}, for those odd $X$ for which $z^X$ is farther than $a_0$ of a turn from $1$, the radial limit of $F(z;\cdot)$ at $e^{2\pi i/X}$ is $\Pi\,(1+O(1/X))/(1-2z^X)$.

\subsection{The coefficient $c_X(a)$}

\begin{proposition}\label{prop:cX}
\textup{(a)} Let $K\subset(0,1)$ be compact. There is $X_0(K)$ such that for all odd $X\ge X_0(K)$ and all $a\in K$ with $|\alpha|<\frac12$,
\[
c_X(a)=-I\bigl((a-1)/b\bigr)\,(1+\rho),\qquad|\rho|\le2\varphi\,e^{-X\Vol(z)/\pi}<1;
\]
in particular $c_X(a)\ne0$.

\textup{(b)} At $a=1/X$, that is $z=\zeta$:
\[
c_X(1/X)=\bigl(1+e^{-3\pi iX/5}\bigr)\,e^{-\pi i/4}\,\tfrac2{\sqrt5}\sin\tfrac{2\pi}5\;e^{-19\pi i/(30X)}\,e^{-\pi iX/30},
\]
which vanishes if and only if $5\mid X$.
\end{proposition}

\begin{proof}
(a) $\rho=-z^Xw\,I(a/b)/I((a-1)/b)$ and $|w|<1$. By \cite[Theorem 2.3]{I} at real $x=1/X$, whose constants are locally uniform in $a$, the quotient $|I(a/b)|/|I((a-1)/b)|$ is $|W|\,e^{-2\kappa}(1+O(1/X))$ uniformly on $K$ (as in \cite[Corollary 10.5]{I}), and $|W|\le\varphi$ because $|W|^2-|W|\le|W^2+W|=1$. Take $X_0(K)$ so large that the factor $1+O(1/X)$ is at most $2$ and $2\varphi e^{-X\Vol(z)/\pi}<1$ on $K$.

(b) Here $z^X=1$, $\alpha=0$, $w=1/\varphi$, and the three points are $b-1/b$, $b$, $b+1/b$. By Lemma \ref{lem:shift} (a), $I(b-1/b)=-I(b)+I(b+1/b)$, so $c_X(1/X)=(1+w)\,I(b)-I(b+1/b)=\varphi\,I(b)-I(b+1/b)$. By \cite[Theorem 2.6 (i)]{I} and Lemma \ref{lem:cont} (the two points depend continuously on $x$), at $x=1/X$: $I(b)=e^{-\pi i/4}\frac2{\sqrt5}\sin\frac\pi5\,q^{-19/60}p^{1/30}$ and $I(b+1/b)=-e^{-\pi i/4}\frac2{\sqrt5}\sin\frac{2\pi}5\,q^{-19/60}p^{19/30}$, with $q^{-19/60}=e^{-19\pi i/(30X)}$, $p^{1/30}=e^{-\pi iX/30}$ and $p^{19/30}=p^{1/30}e^{-3\pi iX/5}$. With $\varphi\sin\frac\pi5=\sin\frac{2\pi}5$ this is the formula. And $e^{-3\pi iX/5}=-1$ if and only if $3X/5$ is an odd integer, that is $5\mid X$.
\end{proof}

\begin{remark}[the amplitude and the Stokes line of the dual series]\label{rem:stokes}
The following is proved in the project repository (addenda v257, v258) and is not part of this paper. As $x=1/X+i\epsilon\to1/X$, the dual series $\cW(T;p)$ and $\cW(p^2T;p)$ of \eqref{eq:exact}, which for real $a$ are not dominated as in the proof of Theorem \ref{thm:finite}, behave like $F$ itself: for $a_0<|\alpha|\le\frac12$ they tend to $1/(1-2z^X)$, and for $|\alpha|<a_0$ they grow like the leading factor of Theorem \ref{thm:odd}, with $\cW(p^2T;p)/\cW(T;p)\to w$. So the threshold $a_0$ is a Stokes phenomenon of the dual series: a saddle point contribution overtakes the contribution of the end point of the sum. Inserted in \eqref{eq:exact}, the growing parts combine to $iPe^{-\pi ia}\,c_X(a)$ times the growing factor; comparison with Theorem \ref{thm:odd} then shows that the amplitude $\fg\,A(1/X;z)$ is $c_X(a)$ times an elementary factor without zeros. Two statements of this paper fit: by Proposition \ref{prop:cX} (b) and Corollary \ref{cor:z1} (b) with $h=1$, both $c_X(1/X)$ and $A(1/X;\zeta)$ vanish exactly when $5\mid X$; and by Proposition \ref{prop:cX} (a), $A(1/X;z)$ then has no zero with $a$ in a compact subset of $(0,1)$ once $X$ is large.
\end{remark}

\section{Formalisation, computations, the literature search, concordance}\label{sec:comp}

\subsection*{Formalisation}
The results of this paper are formalised in Lean~4, with the exceptions and in the forms named below, (version 4.36.0, with Mathlib) in the project repository \url{https://github.com/Quasimondo/mock-theta-census}, folder \texttt{lean/}, in the form in which they were first stated in the addenda of the repository (see the concordance below); the formal proofs depend on the three standard axioms of Lean only. The declarations, in the namespace \texttt{MockTheta}, are:
\begin{itemize}
\item Sections \ref{sec:setting}--\ref{sec:proofeven}: \texttt{Z10.theorem241\_text} (Theorem \ref{thm:odd}; \texttt{Z10.theorem241\_a} is part (a)); \texttt{V231.theorem242} (Theorem \ref{thm:even}); \texttt{V189.lemmaP185\_b} (Lemma \ref{lem:product}, there in a sector of complex $\tau$); \texttt{N76.n76\_P300} (Lemma \ref{lem:block}); \texttt{N76.n76\_P301} (Lemma \ref{lem:sum}); \texttt{V189.lemmaP188} (Lemma \ref{lem:laplace}, there with a complex parameter); \texttt{N44.n44\_P302} (Lemma \ref{lem:saddle}).
\item Section \ref{sec:bounded}: \texttt{N9.n9\_p314} (Lemma \ref{lem:partner}, there for $|z|>2^{-1/m}$ in (a) and $|z|\ge1$ in (b)); \texttt{N76.n76\_thm247} (Theorem \ref{thm:bounded}).
\item Section \ref{sec:amplitude}: \texttt{Z2.lemmaP308} (Lemma \ref{lem:cyclic}); \texttt{Z2.lemmaP309} (Lemma \ref{lem:schurpoly}, and Schur's identities \eqref{eq:schur}); \texttt{Z2.lemmaP310} (Lemma \ref{lem:schur}); \texttt{Z2.theorem245} (Theorem \ref{thm:amp}); \texttt{Z8.corollary99} (Corollary \ref{cor:z1}).
\item Section \ref{sec:state}: \texttt{N50.n50\_t282} (Theorem \ref{thm:finite}, there for odd $X\ge1$ and in the form divided by $1-2z^X$); \texttt{N46.n46\_lemmaP344} and \texttt{N46.n46\_lemmaP350} (Lemma \ref{lem:shift}); \texttt{N56.n56\_thm283} (Theorem \ref{thm:volume}, there as the single bound $|F_{[X]}-\Pi|\le(C/X)\,|\Pi|+3/(2\sqrt2\,\sin\pi a)+C\,X^{1/2}e^{-\kappa}$ for odd $X\ge X_0$, together with the limit; the asymptotic form of $|E_{\mathrm{dec}}|$ is not part of the formal statement); \texttt{N56.n56\_thm288} (Proposition \ref{prop:cX} (a), there for a closed interval $K$; that $X$ is odd is not used in its proof); \texttt{N50.n50\_cor121\_two} (the relation $\varphi\,I(b)=-e^{3\pi iX/5}I(b+1/b)$ behind Proposition \ref{prop:cX} (b)).
\end{itemize}
Not formal declarations of their own: Lemma \ref{lem:cont}, Corollary \ref{cor:radial} (a combination of two declarations), the closed form in Proposition \ref{prop:cX} (b) (a combination of \texttt{N50.n50\_cor121\_two} with the values of \cite[Theorem 2.6]{I}), and the remarks. Each formal statement listed was compared with the statement of the addendum by a second model (file \texttt{docs/lean-review.md} of the repository). The paper differs from the addenda in notation and in two restrictions made here for brevity: $|z|=1$ in Lemma \ref{lem:partner} and $X\ge3$ in Section \ref{sec:state}; in both cases the formal statements are the wider ones. In the other direction, the formal statement of Theorem \ref{thm:volume} is the narrower one, as said in the list: it gives the limit, which is all that is used afterwards, but not the size of $E_{\mathrm{dec}}$.

\subsection*{Computations}
The ancillary files contain two programs with their logs.
\begin{itemize}
\item \texttt{anc/zf4\_series.py} (Python~3 with mpmath, 30 digits, about one minute), for Sections \ref{sec:setting}--\ref{sec:amplitude}: 42 checks. Lemma \ref{lem:saddle} on grids, with $a_0=0.107365841812$; Lemma \ref{lem:product}; Lemma \ref{lem:block} (a) to $10^{-27}$ and (b); Lemma \ref{lem:sum} for a test function; Theorem \ref{thm:odd} from the series itself at five points with $|\alpha|<a_0$ ($|F/\text{leading term}-1|/t$ settles as $t$ is halved twice) and three with $|\alpha|>a_0$; Theorem \ref{thm:even} at four points; Lemma \ref{lem:partner}; Theorem \ref{thm:bounded} at six points, one of them with $0<|\alpha|<a_0$, where the remainder is compared with the saddle term; Lemmas \ref{lem:cyclic}, \ref{lem:schurpoly} and Theorem \ref{thm:amp} (b), (d), (e) at five points to $10^{-27}$; Lemma \ref{lem:schur} and Corollary \ref{cor:z1} (a), (b) for all $136$ fractions $h/m$ with odd $m\le25$, and (c) at three roots.
\item \texttt{anc/zf4\_state.py} (Python~3 with mpmath and numpy, double precision for the integrals, about eight minutes), for Section \ref{sec:state}: 12 checks. Faddeev's function and the integrals are computed as in the programs of \cite{I}. Theorem \ref{thm:finite} at $X=3,5,7$ for four real and two complex $a$ (relative difference $10^{-12}$) and at $X=9,15$ over the contours of \cite{I}; Corollary \ref{cor:radial} from the series at three points; Lemma \ref{lem:shift}; Theorem \ref{thm:volume} for $X=17,33,65,129$ at $a=\frac12,0.3,0.75$ ($X|\rho_1|$ between $1.2$ and $1.8$, $|E_J|$ below its bound, $|E_{\mathrm{dec}}|$ divided by its formula tending to $1$); Proposition \ref{prop:cX} (a) at nine points and (b) for $X=3,5,7,9,15,25$ (from the second form of \eqref{eq:cX}, which is the stable one numerically).
\end{itemize}
In the checks of statements with an error term $O(t)$ the criterion is that the quotient by $t$ changes by less than $15$ per cent between the last two of three values of $t$; this is a test of the statement as it is printed, not of the constant.

\subsection*{The literature search}
The search was made by a separate session of Claude Opus 5.5 with access to the papers, which read the statements used below from the page images; its reports are \texttt{psi\_star/literature/s17-readings-2026-12-30.md} and \texttt{l28-readings-2026-12-30.md} in the repository (requests S17, L28).

\emph{Asymptotics at roots of unity.} Garoufalidis and Zagier \cite[Theorem 3.1]{GZ} give, for Nahm sums $\sum q^{Q(n)}/\prod(q;q)_{n_i}$ with a positive definite form and odd $m$, the asymptotics as $q\to\zeta$ at the positive real solution of Nahm's equation, with a constant that is a product of a cyclic quantum dilogarithm and a finite sum. Their proof uses that the summands are positive with a unique peak. The correspondence with Theorem \ref{thm:odd} is $\prod_\rho(1+\zeta^\rho y)^{\rho/m}=D_\zeta(-y)^{1/m}(1+y)$ for the factor $\fg$, and their finite sum for $A$. The series $F$, with $(-q;q)_n$ in the numerator, $z$ on the unit circle, a complex saddle and the regime $|\alpha|>a_0$, is outside their theorem.

\emph{Radial limits.} At $z=1$ the bounded term is \cite[Theorem 1.2 (a)]{BKLMR} (see after Lemma \ref{lem:partner}). The other papers on radial limits of mock theta functions that were read (Bringmann--Rolen; Jang--L\"obrich; Carroll--Corbett--Folsom--Thieu) give constants at rational points and have no growth term, amplitude or threshold. Values at a root of unity with a continuous variable, by repetition of blocks, are \cite[Proposition 1.6]{FM}. The search (the Hexagon repository, the arXiv, Semantic Scholar, and the papers citing \cite{GZ}) found nothing with a continuous variable on the circle, growth on an arc and a threshold of the kind of $a_0$.

\emph{The matrix.} See the paragraphs after Lemma \ref{lem:schurpoly}, Lemma \ref{lem:schur} and Theorem \ref{thm:amp}. No paper that was read links the eigenvector to the radial amplitude of a $q$-series. In \cite[Table 1]{BM}, in the version on the arXiv, the entry for $Q_{m-2}$ in the row $m=5\mu$ does not agree with the recursion; it is not used here.

\subsection*{Concordance}
The repository numbers its notes as addenda. Theorems \ref{thm:odd}, \ref{thm:even} with Lemmas \ref{lem:block}, \ref{lem:sum}, \ref{lem:saddle} are Theorems 241, 242 and Lemmas P300--P302 of v231; Lemmas \ref{lem:product}, \ref{lem:laplace} are Lemmas P185 (b), P188 of v189. Lemma \ref{lem:partner} and Theorem \ref{thm:bounded} are Lemma P314 and Theorem 247 of v236 (written by Gemini Neon; the proof was gone through again for this paper). Section \ref{sec:amplitude} is v234: Lemmas P308--P310, Theorem 245, Corollary 99; Remark \ref{rem:amp} (a) refers to v233 (Theorem 244), (b) to v246, (c) to v237 and v241. In Section \ref{sec:state}: Theorem \ref{thm:finite} and Theorem \ref{thm:volume} are Theorems 282, 283 of v254 (written by Claude Opus 5.5), Lemma \ref{lem:shift} is Lemma P344 of v254 with Lemma P350 of v258, Proposition \ref{prop:cX} is Theorem 288 of v258 with Corollary 121 of v259, and Remark \ref{rem:stokes} refers to Theorem 286 and Corollary 119 of v257. The statements are those of Section 7 and of part of Section 8 of the announcement \texttt{docs/draft-zfamily-v10.md}.

\end{document}